%% file: numerators.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs,mathrsfs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Kloosterman fractions with a free numerator and convolutions in arbitrary residue classes},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ph}{\varphi}

\newcommand{\ZZ}{\mathbb Z}

\newcommand{\cL}{\mathcal L}

\newcommand{\cR}{\mathcal R}
\newcommand{\cE}{\mathcal E}
\newcommand{\cB}{\mathcal B}

\newcommand{\cJ}{\mathcal J}
\newcommand{\cM}{\mathcal M}

\newcommand{\cF}{\mathcal F}

\newcommand{\F}{\mathbb F}
\newcommand{\ii}{\mathrm i}

\newcommand{\rad}{\operatorname{rad}}

\newcommand{\pre}{\preccurlyeq}

\newcommand{\ov}{\overline}

\newcommand{\e}{\mathrm e}
\newcommand{\indc}[1]{\mathbf1_{\{#1\}}}

\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\T}{\mathbb T}

\makeatletter
\renewcommand*\l@section{\vskip3.1pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Kloosterman fractions with a free numerator\\[3pt]
and convolutions in arbitrary residue classes\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $m,n$ run through subintervals of $(\sqrt X,2\sqrt X]$.
Weight each $n$ by a complex number $\beta_n$ common
to all moduli, with $\sum_n|\beta_n|^2\le\sqrt X$.
For each fixed $\eps>0$ we obtain a power saving over $X$
in the sum over $q\le X^{35/69-\eps}$ of the maximal
discrepancies of $mn$ in reduced residue classes. The class,
the two intervals and an optional upper bound on $mn$ may
all depend on $q$.

An additive twist in $m$ with a different real frequency
at each modulus requires at most one explicit rational
correction. We give second moment bounds for unequal lengths.
Comparing additive denominators with character conductors
then allows weights on $m$ of Fourier norm growing as a
small power of $X$. An interval Siegel--Walfisz condition
on either sequence gives every logarithmic saving for
these weights.

The main estimate concerns Kloosterman fractions with a
numerator chosen independently at each denominator.
After amplification we turn one of two numerators into
a linear frequency and sample a fourth moment in that
frequency. The other numerator stays fixed during
completion. For translated blocks of frequencies,
determinants identify the terms that require a direct count.
\end{abstract}
\tableofcontents
\clearpage
\input{distribution}
\par\Needspace{6.5\baselineskip}
\input{fractions}
\par\Needspace{6.5\baselineskip}
\input{context}
\par\Needspace{6.5\baselineskip}
\input{spacing}
\par\Needspace{6.5\baselineskip}
\input{determinants}
\par\Needspace{6.5\baselineskip}
\input{fourth}
\par\Needspace{6.5\baselineskip}
\input{completion}
\par\Needspace{6.5\baselineskip}
\input{denominators}
\par\Needspace{6.5\baselineskip}
\input{phases}
\par\Needspace{6.5\baselineskip}
\input{levels}
\par\Needspace{6.5\baselineskip}
\input{conductors}
\par\Needspace{6.5\baselineskip}
\input{weights}
\par\Needspace{12\baselineskip}
\input{primes}
\input{references}
\end{document}

%% file: distribution.tex
\section{Choosing the residue class}\label{sec:distribution}

Let $Y=\sqrt X$ and let $q>Y$. For a fixed $n$ coprime
to $q$, at most one $m$ in $(Y,2Y]$ solves $mn\equiv c\bmod q$.
A count with error $O(1)$ for each $n$ can therefore lose
the entire main term. There is a second difficulty when we
maximize over $c$ before summing over $q$. Two different
moduli in a dispersion argument can bring in two unrelated
residues. We will keep one of these residues fixed during
completion and average out the other. The same choice of
weights on $n$ must serve all the moduli.

Write $n\sim N$ for $N<n\le2N$, and take
$X=MN$ with $M,N\ge1$. Let $I,J$ be subintervals of
$(N,2N],(M,2M]$, respectively. Lengths and cutoffs
are real. Sums run over integers, and an empty interval
is allowed. For $q\ge1$ and $(q,c)=1$ put
\[
  \Delta_q(l;c)=\indc{l\equiv c\bmod q}
                  -\frac{\indc{(l,q)=1}}{\ph(q)}.
\]
Only reduced residue classes enter any maximum over $c$.
Throughout, $\beta$ is a single sequence of complex numbers
on $n\sim N$, common to the moduli. We use the unnormalised Euclidean
norm on this dyad. Set
\[
 D_q=\max_{c,I,J}
       \abs{\sum_{n\in I}\sum_{m\in J}\beta_n\Delta_q(mn;c)} .
\]

\begin{thm}\label{th:balanced}
Suppose $M=N=\sqrt X$ and $\sum_n|\beta_n|^2\le N$.
For each $\eps>0$ there is $\delta>0$ such that
\begin{equation}\label{eq:balanced}
            \sum_{q\le X^{35/69-\eps}} D_q
                         \ll_\eps X^{1-\delta}.
\end{equation}
One can include a further condition $mn\le y$ with
$y$ also chosen in the maximum, possibly decreasing $\delta$.
\end{thm}

For example, $\beta$ can restrict $n$ to primes or to an
arbitrary subset of the primes. There is no distribution
hypothesis on this set. On the other hand, $m$ in
Theorem~\ref{th:balanced} runs through a whole interval.
Grouping two short prime factors into $m$ would change this
weight. Section~\ref{sec:primes} gives the precise application
to terms of Heath-Brown's identity.

\subsect{An arbitrary additive frequency}
Write $\T=\R/\ZZ$, $\e(t)=\exp(2\pi\ii t)$ and
$\e_q(t)=\e(t/q)$. Division in the argument of $\e_q$
uses inversion modulo $q$. A character of modulus one
is identically one. For $\xi\in\T$ put
\[
 S_q=\sum_{n\in I}\sum_{m\in J}
              \beta_n\e(m\xi)\Delta_q(mn;c).
\]
To see why a correction may now be necessary, take $q=3$,
$c=1$, $\xi=1/3$, $\beta_n=\indc{n\equiv1\bmod3}$ and
the two full intervals. Then each $n\equiv1\bmod3$ sees the values $1/2,-1/2,0$ of
$\Delta_3(mn;1)$ on the successive classes $1,2,0$ of $m$.
A period therefore contributes
$(\e(1/3)-\e(2/3))/2=\ii\sqrt3/2$. Counting periods and
then the allowed $n$ gives
\[
          S_3=\ii\sqrt3\,X/18+O(M+N).
\]
Thus a single small modulus can already prevent a power
saving. The correction will remove the corresponding
Fourier coefficient before we average.

Put $D=X^{1/16}$. We consider $M\ge X^{37/76}$ and
$X$ sufficiently large. With $\|\cdot\|_{\T}$ denoting
distance to the nearest integer, there is at most one
reduced fraction $b/d$ on $\T$ satisfying
\begin{equation}\label{eq:rational}
       d\le D,\qquad \|\xi-b/d\|_{\T}\le\sqrt D/M .
\end{equation}
Indeed, distinct fractions have distance at least $D^{-2}$
and $2D^{5/2}<M$. When this fraction exists and $d\mid q$, set
\begin{equation}\label{eq:local}
 L_q=\frac1q\sum_{m\in J}\e((\xi-b/d)m)
    \sum_{\substack{n\in I\\(n,q)=1}}\beta_n
       \left(\e_d(bc/n)-\frac{\mu(d)}{\ph(d)}\right).
\end{equation}
In all other cases set $L_q=0$. The parentheses vanish
for $d=1$, so $L_q=0$ at $\xi=0$ and also for every
$\xi$ when $q$ is prime and $q>D$. Write
\[
     D_q^*=\sup_{c,I,J,\xi}|S_q-L_q|,
 \qquad
     \cM_Q(F)=\left(Q\sum_{q\sim Q}|F_q|^2\right)^{1/2}.
\]
For $Q\ge1$, Cauchy's inequality gives
$\sum_{q\sim Q}|F_q|\le\sqrt2\,\cM_Q(F)$.
A supremum over $Q\le Q_0$ of these means uses moduli
up to $2Q_0$. All choices indexed by $q$ are made on
this larger range when needed.

\begin{thm}\label{th:general}
Let $\norm{\beta}_2\le\sqrt N$ and put
$\mu_0=\log M/\log X$.
\begin{enumerate}
\item For $M\ge X^{37/76}$, $Q\ge M$ and
$Q^{69}\le M^{54}N^{16}$, we have
\begin{equation}\label{eq:triangle}
  \cM_Q(D^*)\ll_\eta
        X^{1+\eta}\left(\frac{Q^{69}}{M^{54}N^{16}}\right)^{1/80}
                \qquad(\eta>0).
\end{equation}
\item For each $\eps>0$ assume that
\begin{equation}\label{eq:cumrange}
   37/76+\eps\le\mu_0\le16/31,\qquad
   1\le Q_0\le X^{(16+38\mu_0)/69-\eps}.
\end{equation}
Then for some $\delta>0$ depending only on $\eps$,
\begin{equation}\label{eq:cum}
  \sum_{q\le Q_0}D_q^*
   +\sup_{1\le Q\le Q_0}\cM_Q(D^*)\ll_\eps X^{1-\delta}.
\end{equation}
In \eqref{eq:cum} we can allow the restriction $mn\le y$
in both $S_q$ and $L_q$, with $y$ in the supremum defining
$D_q^*$, after a possible decrease of $\delta$.
\end{enumerate}
\end{thm}

At $\mu_0=1/2$ the endpoint in \eqref{eq:cumrange} is
$35/69=1/2+1/138$. At $\mu_0=0.49$ it is still larger
than $0.5017$. Taking $\xi=0$ gives Theorem~\ref{th:balanced},
by using a smaller $\eps$ in \eqref{eq:cumrange} if needed.
For $D_q$ alone, the upper limit on $\mu_0$ in
\eqref{eq:cumrange} can be dropped, as we explain in
Section~\ref{sec:levels}. For the twisted sum, a
Siegel--Walfisz condition on $\beta$ is necessary and
sufficient to omit \eqref{eq:local} with arbitrary
logarithmic saving when $Q_0$ grows at least as a
positive power of $X$ (Corollary~\ref{cor:sw}).
Proposition~\ref{prop:transfer} compares additive and
multiplicative cutoffs for two general sequences.
Theorem~\ref{th:weights} uses this comparison to treat
a Fourier norm growing as a small power of $X$.

%% file: fractions.tex
\section{Maxima of sums of Kloosterman fractions}\label{sec:fractions}

The Fourier expansion of $\Delta_q(mn;c)$ in $m$ produces
the sums
\[
  K_q(b;I)=\sum_{\substack{n\in I\\(n,q)=1}}\beta_n\e_q(b/n).
\]
The two parameters $c$ and $\xi$ will determine a block of
numerators $b$ for each $q$. Even at a single frequency, the
reduced denominator $d_q(b)=q/(q,b)$ matters.

In estimates for these sums, $F\pre G$ means
$|F|\ll_\eta(2QN)^\eta G$ for every $\eta>0$. When we
return to products we allow $X^\eta$ in place of
$(2QN)^\eta$. A fixed number of these losses can be
combined by dividing $\eta$ among the estimates. All implied constants are independent of
the choices in the maxima. Logarithms are natural. Empty
maxima of absolute values are zero. Write $\tau(r)$ for
the number of positive divisors of $r$.

\begin{thm}\label{th:free}
Let $Q\ge2$, $N\ge1$ and $1\le D_0\le 2Q$. Then
\begin{equation}\label{eq:free}
 \left(\sum_{q\sim Q}
       \max_{\substack{b\bmod q,\ I\\ d_q(b)\ge D_0}}
            |K_q(b;I)|^2\right)^{1/2}
 \pre \sqrt{QN}\,\norm{\beta}_2
     \left\{ Q^{-1/80}(Q/N)^{1/5}
                +N^{-1/34}+D_0^{-1/2}\right\}.
\end{equation}
\end{thm}

For $Q=N$ and $(b,q)=1$ this saves a factor
$Q^{1/80}$ up to $Q^\eta$ over Cauchy's inequality.
At the other end, the exponent of $D_0$ is forced for
$2\le D_0\le Q^{1/40}$. Take an integer $d$ between
$D_0$ and $2D_0$ and let $\beta_n=\e_d(-1/n)$ on
$(n,d)=1$, zero elsewhere. For each of the $\gg Q/D_0$
multiples $q\sim Q$ of $d$, take $b=q/d$. On the full
interval the sum is
\[
     Q\ph(q)/q+O(\tau(q))\gg_\eta Q^{1-\eta}
\]
by inclusion-exclusion and the divisor bound. All these
choices use the same $\beta$. Their quadratic norm over
the moduli is $\gg_\eta Q^{1-\eta}\sqrt{Q/D_0}$.
In the indicated range the denominator term is at least
as large as each of the other two terms in \eqref{eq:free}.

\subsect{Keeping a block of frequencies}
Place an interval of frequencies wherever desired by choosing
an integer $\kappa_s$ at each $s\sim Q$. Let $c_s$ be a
unit modulo $s$ and put $p_s(h)=\kappa_s+h$.
Allow weights $\lambda_s,\gamma_{s,h}$ with
\[
 \sum_{s\sim Q}|\lambda_s|^2\le Q,\qquad
 |\gamma_{s,h}|\le1,\qquad
 \gamma_{s,h}=0\ \text{if }(p_s(h),s)>H .
\]
For $H\ge1$, define
\begin{equation}\label{eq:block}
 \cB=\sum_{s\sim Q}\lambda_s\sum_{0\le h\le H}
    \gamma_{s,h}K_s(c_s p_s(h);I_{s,h}),
\end{equation}
where the $I_{s,h}$ are arbitrary subintervals of $(N,2N]$.

\begin{prop}\label{prop:block}
Assume $\norm{\beta}_2\le\sqrt N$. Let
\[
   (\log(2QN))^4\le U\le (2QN)^4,\qquad
   R=4QU/N,\qquad 1\le H\le\min(U,R,\sqrt Q).
\]
For $QN$ sufficiently large,
\begin{equation}\label{eq:bnd}
 \frac{|\cB|}{QNH}
   \pre
     \left(\frac{1+N/Q}{U}\right)^{1/2}
     +\left(\frac{Q}{NUH^3}\right)^{1/8}
     +\left(\frac{QU}{N}\right)^{1/2} Q^{-1/16}H^{-1/8}.
\end{equation}
\end{prop}

The freedom in $\gamma_{s,h}$ allows a separate absolute
value at each frequency. The weight $\lambda_s$ then gives a
second moment in $s$ by duality. In the application,
$H$ near $Q/M$ is decisive. Using only
Theorem~\ref{th:free} on this block would cost, for
$M=N=\sqrt X$ and $Q\ge M$, a term
\[
            \frac{Q}{M}Q^{-1/80}(Q/N)^{1/5}
                  = Q^{19/16}X^{-3/5}
\]
relative to $X$. This term reaches one at $Q=X^{48/95}$.
Both negative powers of $H$ in \eqref{eq:bnd} contribute
to the larger exponent in \eqref{eq:balanced}.

\subsect{The order of the choices}
We average over small primes $u$ and group according to
$su\bmod n$. Squaring leads to an equation
$su-tv=rn$ when $s$ and $t$ are coprime. One term of
the phase is now linear in $r$, with a frequency depending
on $c_t$ and on the second choice of $h$. For fixed $u$
we sample a fourth moment in this linear frequency. The
integral retains the first numerator and allows completion
in $t$. This accounts for the two different uses of $H$.
The second list of $H$ frequencies supplies spacing for the
sampling inequality. The first list supplies congruences in
a count of rational equalities inside the fourth moment.

The translation $\kappa_s$ still occurs in a greatest
common divisor in the completed sum. A large divisor can
occur systematically if many linear forms share a rational
root. We select the roots before summing in the second
modulus, but count the terms they contribute only after
that modulus is fixed. Section~\ref{sec:determinants}
gives the two estimates that make this possible.

%% file: context.tex
\section{Related estimates}\label{sec:context}

\subsect{Common numerators}
We use the amplification of Duke, Friedlander and
Iwaniec \cite[(3.4)--(3.5), (3.10)--(3.15)]{DFIfr}
in the form described in
\cite[\S1.3]{PascadiFractions}. The trilinear problem
of Bettin and Chandee \cite[Theorem~1]{BCfractions}
involves a sum over a third sequence indexed by the
numerator. See also Dong, Robles and Zeindler
\cite[Theorem~1.1]{DRZ} and Pascadi
\cite[Theorems~1.1 and~1.2]{PascadiFractions}.
For instance, on two dyads of scale $Q$, Pascadi's
bilinear bound for a single nonzero integer $b$ of
size $O(Q^{4/3})$ gives, on extending the two sequences
by zero up to $\lfloor 2Q\rfloor$,
\[
  \abs{\sum_{s\sim Q}\lambda_s K_s(b;(Q,2Q])}
       \ll_\eta Q^{11/12+\eta}\norm{\lambda}_2\norm{\beta}_2 .
\]
At a fixed numerator the saving $1/12$ here exceeds the
$1/80$ in Theorem~\ref{th:free} for unit numerators.
In the trilinear estimate the coefficients of the numerator
are common to all denominators. For spectral estimates
in this setting see \cite[Theorems~1.1--1.3]{Arzeno}
and \cite[Section~2]{Pouly2026Pairs}.
In \eqref{eq:block} the support of the third sequence,
its step modulo $s$ and its coefficients can all depend
on $s$. With one numerator per modulus, partitioning the moduli by
their chosen $b$ and applying the displayed estimate to
each part can cost $Q^{1/2}$ by Cauchy's inequality in $b$.
This exceeds the saving.
Shen \cite[Theorem~4 and Lemmas~5--8]{Shen} estimates
a second moment for the parity of inverses over odd moduli
with arbitrary coefficients. His reduction uses bilinear
estimates with a common numerator.

A later estimate \cite[Theorem~2.1]{Pouly2026Moments}
takes even moments over nonzero residues $x\bmod q$.
For $Q\ge2$, $1\le N\le Q$ and $|\beta_n|\le1$,
take $H=1$ and $a_{n,1}=\beta_n/3$, with all other
entries zero. The supremum norm and the two jumps of
this row add up to $|\beta_n|$. For $1\in I$ and
$J\subset(N,2N]$, the sum $S_{q,I,J}(x)$ there is
$K_q(x;J)/3$. Each $x$ has weight $1/q$ in the moment. In \eqref{eq:free} we take the
maximum over $x$ with $d_q(x)\ge D_0$ before summing
over $q$.

\subsect{A numerator following a line}
In \cite[Theorem~2.1]{Pouly2026SlopesVtwo} the numerator
has the form $a(\lfloor \xi q\rfloor+j)$, with $a,\xi,j$
common to the moduli. A thin strip around a line enters
the proof. The corresponding distribution result
\cite[Corollary~1.2]{Pouly2026SlopesVtwo} already isolates
a rational term for one additive phase at level $0.50025$
near equal lengths. Theorem~1.3 there permits a choice
from a common list under a size restriction on the list.
Here both the class and the frequency vary without any
such restriction. The proof uses only a fourth moment,
with the Weil--Estermann bound as the input for complete
exponential sums.

\subsect{Restrictions on the two coefficients}
The dispersion result of Fouvry and Radziwi\l\l{}
\cite[Theorem~1]{FRbalance} allows two divisor-bounded
real sequences in a fixed class, with their Siegel--Walfisz
hypothesis on the sequence of length $N$. The integer
$a$ specifying the class is common to the moduli,
$1\le |a|\le X$. Their dyadic range is
\[
             N^{56/23}X^{-17/23+\eps}\le Q\le NX^{-\eps}.
\]
Wright \cite[Theorem~2.2]{WrightII} replaces the lower
endpoint by $N^{34}X^{-17+\eps}$, retaining the upper
restriction. The estimates in \cite[Theorem~1.5]{DRZ}
and \cite[Theorem~1.8]{Arzeno} also require $Q$ to be
smaller than $N$ by a power of $X$. For more unequal
lengths see \cite[Theorems~1.1 and~1.2]{FRunbalanced},
\cite[Corollary~2.2 and Theorem~2.3]{WrightI} and
\cite[Corollary~1.4]{PascadiFractions}.
Part~2 of \cite[Theorem~1.1]{Pouly2026Pairs}
also has $Q\le N$. The interval in the present result
allows us to take $Q$ greater than both lengths and to
take the maximum over the class inside the sum. When both
coefficients are general, the elementary bound for the
sum of the absolute Fourier coefficients of the first
one can exceed our saving by a power of $X$.

Near equal lengths, \cite[Theorem~1.2, (1.8)]{Pouly2026Inverses}
bounds the variation of the first weight after removing
a power $m^{it}$. For a periodic weight,
\cite[Theorem~1.4]{Pouly2026Tables} uses an average of
the table over one class modulo the greatest common
divisor of its period and $q$. Both maxima allow decreasing
regions and classes represented by small integers. The
weights are common to the moduli. Here the class can be
any unit, and Theorem~\ref{th:weights} allows a separate
first weight at each modulus under a Fourier norm bound.

One can also keep the full class maximum with two
divisor-bounded sequences by restricting the moduli.
For instance, \cite[Theorem~1.1]{Pouly2026Fibres}
treats smooth moduli beyond the square root under a
Siegel--Walfisz condition on either sequence.

For the prime counting function itself, the full maximum
over classes occurs in the conjecture of Elliott and
Halberstam \cite{EH}. Maynard \cite[Theorems~1.1 and~1.2]{May}
treats primes to moduli with specified factors, with a
weak error for the full maximum and an arbitrary logarithmic
saving for a restricted choice of classes. Myung
\cite[Theorems~1.6 and~1.7]{Myung} reports uniform results
for smooth moduli and for families with prescribed factors.
Our application in Section~\ref{sec:primes} restricts the
terms of the prime identity and keeps all moduli. Even for
a prime modulus, grouping two variables together need not
produce a free variable.

%% file: spacing.tex
\section{Amplification and the second list of frequencies}\label{sec:spacing}

Squaring \eqref{eq:block} introduces two moduli $s,t$.
If both numerators stayed in the phase, summing over $t$
would also vary $c_t$ and $\kappa_t$. We will move their
contribution into the points at which we sample a
trigonometric polynomial. Its fourth moment can then be
summed over the second modulus with $c_s,\kappa_s$ fixed.
Sections~\ref{sec:spacing}--\ref{sec:completion} prove
Proposition~\ref{prop:block}.

\subsect{Common interval}
By Fourier inversion it suffices to take every
$I_{s,h}=(N,2N]$. Indeed, for $\alpha\in\T$ the polynomial
$\sum_{m\in I_{s,h}}\e(-m\alpha)$ is bounded in absolute
value by a common majorant
$C\min(N,\|\alpha\|_{\T}^{-1})$. Divide by that majorant,
include the quotient in $\gamma_{s,h}$, and apply the
full interval estimate to $\beta_n\e(n\alpha)$. The
majorant has integral $O(\log(2N))$. We will also use
this argument in a second moment by Minkowski's inequality.

\subsect{The first square}
Let $u,v$ always denote primes in $(U,2U]$. For any
$n\sim N$ the number of $u$ coprime to $n$ is
$\gg U/\log U$ by the prime number theorem and the bound
$O(\log(2N))$ for the number of prime factors of $n$.
Denote this count of admissible primes by $P(n)$.
Average each term over them and group by $su\bmod n$.
Cauchy's inequality in $n$ and the residue costs
$\sum_{n\sim N}n|\beta_n|^2/P(n)^2
 \pre N\norm\beta_2^2/U^2$. Thus
\begin{align}
  |\cB|^2 &\pre \frac{N\norm{\beta}_2^2}{U^2} W ,
                                                    \label{eq:cauchy}\\
 W&=\sum_{n\sim N}\sum_{x\bmod n}
  \abs{\sum_{\substack{s\sim Q,\,u\\ (su,n)=1\\su\equiv x\bmod n}}
        \lambda_s\sum_{0\le h\le H}
               \gamma_{s,h}\e_s(c_s p_s(h)/n)}^2 .     \label{eq:W}
\end{align}
In particular the square of the left side of
\eqref{eq:bnd} is $\pre W/(QUH)^2$.

The prime number theorem can be avoided by widening
the interval to $(U,64U]$. To see this, write
$\vartheta(t)=\sum_{p\le t}\log p$ over primes.
The inequality $\vartheta(2m)-\vartheta(m)\le
\log\binom{2m}{m}\le2m\log2$ at powers of two gives
$\vartheta(U)\le4U\log2$. Hence
$\pi(U)\le\sqrt U+2\vartheta(U)/\log U\le8U/\log U$
for large $U$. In the other direction, at $m=\lfloor32U\rfloor$,
\[
   \frac{4^m}{2m+1}\le\binom{2m}{m}\le (2m)^{\pi(2m)}
\]
since each prime power contributes at most one to the
corresponding valuation by the factorial formula.
Thus $\pi(64U)\ge12U/\log U$ for large $U$. The wider
interval still leaves $\gg U/\log U$ choices after
excluding primes dividing $n$. In the argument below it
suffices then to replace $R$ by $128QU/N$, which changes
only absolute factors.

Denote the indices of the conjugate copy by $t,v,k$.
The terms with $su=tv$ contribute $\pre NQUH^2$ to $W$.
For each product this follows by Cauchy's inequality over
its $\pre1$ representations and then summing
$|\lambda_s|^2$. Elsewhere $n$ divides a nonzero integer
$su-tv$ of polynomial size in $QN$, giving $\pre1$
choices for each $s,t,u,v$. We can now discard pairs
with $u=v$ or $(st,uv)>1$ at cost
$\pre Q^2UH^2$. For fixed $s,t$ there are $\pre U$
pairs of primes so excluded, and $\sum_s|\lambda_s|\ll Q$.

\subsect{Common prime divisors}
Write, uniquely,
\begin{equation}\label{eq:split}
  s=s_0a,\qquad t=t_0b,\qquad
  \rad(s_0)=\rad(t_0),\qquad (ab,s_0t_0)=(a,b)=1.
\end{equation}
Here $\rad$ is the product of the distinct prime divisors.
Each common prime occurs in $s_0,t_0$ with its full valuation
in $s,t$ respectively. Interchanging the copies conjugates
the sum, so it suffices to bound the groups with $s_0\ge t_0$.
Put
\[
  g=(s_0,t_0),\quad e_1=s_0/g,\quad e_2=t_0/g,\quad
  w=[s_0,t_0],\quad A=Q/s_0,\quad B=Q/t_0.
\]
Brackets on positive integers denote the least common
multiple. Thus $a\sim A$, $b\sim B$ and $1/2\le A\le B$.
As $(n,g)=1$, the congruence after squaring becomes
\begin{equation}\label{eq:diff}
        e_1au-e_2bv=rn,\qquad 0<|r|\le R_g=R/g .
\end{equation}
Conversely, under the retained coprimalities, the two terms
on the left are coprime. Thus $(rn,abuv)=1$ follows from
\eqref{eq:diff}, and we impose $(n,w)=1$ separately.
Only $R_g\ge1$ needs consideration. By the Chinese
remainder theorem the product of the two phases is
\begin{equation}\label{eq:CRT}
 \e_a\left(\frac{-c_s p_s(h) r}{s_0e_2 b v}\right)
 \e_b\left(\frac{-c_t p_t(k) r}{t_0e_1 a u}\right)
 \e_{s_0}\left(\frac{c_s p_s(h)}{a n}\right)
 \e_{t_0}\left(\frac{-c_t p_t(k)}{b n}\right).
\end{equation}
For instance $n^{-1}\equiv-r/(e_2 b v)\bmod a$.
We used $(e_2 b v,a)=1$ in this reduction. A
shared prime may divide $r$, so the last two characters
retain $n$ itself.

\subsect{Sampling}
Fix $s_0,t_0,u$ as above. Sum below over $a,b$ as in
\eqref{eq:split}, with $(u,st)=1$. We may take unused
weights to be zero and extend $c_t$ by arbitrary units.
Define
\begin{equation}\label{eq:T}
 T_{a,b}(\alpha,z)=\sum_{v,r,h}
     \gamma_{s,h}\e_a\left(\frac{-c_s p_s(h)r}{s_0e_2 b v}\right)
    \e(\alpha r)\e_{s_0}\left(\frac{c_s p_s(h)}{a n}\right)
    \e_{t_0}(z/n)
\end{equation}
for $\alpha\in\T$, $z\bmod t_0$. Here $v\ne u$,
$(v,st)=1$, $0\le h\le H$, and \eqref{eq:diff}
defines an integer $n\sim N$ with $(n,w)=1$.
Set
\[
 \theta_0=\frac1b\left(\frac{-c_t}{t_0 e_1 a u}\bmod b\right),
 \quad \alpha_k=p_t(k)\theta_0,\quad
 z_k=-c_t p_t(k)/b\bmod t_0.
\]
For $b=1$ take $\theta_0=0$. By \eqref{eq:CRT} the
contribution at these fixed $s_0,t_0,u$ is bounded by
\[
  \sum_{a,b}|\lambda_s\lambda_t|
                    \sum_{0\le k\le H}|T_{a,b}(\alpha_k,z_k)|.
\]

Let $L_{a,b}$ be the maximum number of the $\alpha_k$,
counted with multiplicities, in an arc of length $1/R_g$.
We claim that
\begin{equation}\label{eq:spacing}
 \sum_{a,b} L_{a,b}\pre AB E,\qquad
 E=1+g(1+s_0/t_0)H/R+(s_0+t_0)H/Q .
\end{equation}
Subtract one point in the arc. Other points give nonzero
differences $|j|\le H$ with
$\|j\theta_0\|_{\T}\le1/R_g$. Fix $b$. As $a$ runs
over the units modulo $b$, its inverse is multiplied by
a fixed unit in the formula for $b\theta_0$. The number of
admissible residue classes of $a$ for a given $j$ is
$O(b/R_g+(b,j))$, by counting multiples of $(b,j)$
and their preimages. Each class occurs $O(1+A/B)$ times.
Now $\sum_{1\le j\le H}(b,j)\le H\tau(b)$. Summing first
over $j$ and then over $b$ gives \eqref{eq:spacing},
also for $b=1$.

For a trigonometric polynomial $T$ of degree at most $R_g$,
\begin{equation}\label{eq:sample}
       \sum_{0\le k\le H}|T(\alpha_k)|^4
       \ll R_g L_{a,b}\int_{\T}|T(\alpha)|^4\dd\alpha .
\end{equation}
Indeed, on each arc of length $1/R_g$ centred at $\alpha_k$
we can bound the value of $|T^2|^2$ at the centre by its
average plus the integral of the absolute derivative.
The arcs overlap at most $L_{a,b}$ times. The integral of
the absolute derivative over $\T$ is at most
$2\norm{T^2}_2\norm{(T^2)'}_2\ll R_g\norm{T^2}_2^2$ by
Parseval, using normalized Lebesgue measure.

Define
\[
 I_{a,b}=\sum_{z\bmod t_0}\int_{\T}|T_{a,b}(\alpha,z)|^4\dd\alpha,
 \qquad
 P_i=\left(\sum_{\substack{s\sim Q\\i\mid s}}|\lambda_s|^2\right)^{1/2}.
\]
H\"older's inequality in $k$ and \eqref{eq:sample}, summed
over $z$, give a bound $O(H^{3/4}(R_g L_{a,b}I_{a,b})^{1/4})$
for the inner sum of absolute values. Cauchy's inequality
in $a,b$, first for the weights and then for the two
remaining factors, gives
\begin{align}
 &\sum_{a,b}|\lambda_s\lambda_t|
             \sum_{0\le k\le H}|T_{a,b}(\alpha_k,z_k)|
                                                 \notag\\
 &\hspace{12mm}\ll
     H^{3/4}R_g^{1/4}P_{s_0}P_{t_0}
       \left(\sum_{a,b}L_{a,b}\right)^{1/4}
       \left(\sum_{a,b}I_{a,b}\right)^{1/4}.        \label{eq:holder}
\end{align}
The choices $c_t,\kappa_t$ now enter only through the
spacing cost. In particular $I_{a,b}$ contains no weight
depending on the second choice of class or frequency.
The first translation $\kappa_s$ still enters a greatest
common divisor in completion. We treat that dependence next.

%% file: determinants.tex
\section{Linear forms with a freely chosen argument}\label{sec:determinants}

To complete the sum over $b$ in \eqref{eq:holder}, we
will need to average a greatest common divisor over $a$.
For any nonzero integer $j$ of size at most a fixed power
of $2QN$ we have
\begin{equation}\label{eq:gcd}
       \sum_{a\sim A}\sqrt{(a,j)}
       \le \sum_{d\mid j}\sqrt d\sum_{\substack{a\sim A\\d\mid a}}1
       \le 2A\tau(|j|)\pre A .
\end{equation}
This fails for $j=F x_a+G$ with $x_a$ chosen at will,
even for $F=1$. The argument $x_a$ will be shared by
many forms. The next lemma allows for the possibility of
an exact zero as well as divisibility by a large modulus.

\begin{lem}\label{lem:det}
Let $\Omega$ be a finite list, with repetitions allowed,
of forms $F_i x+G_i$ with integer coefficients of size at
most a fixed power of $2QN$ and $F_i\ne0$. Let
$1/2\le A\le Q$. For each $a\sim A$ choose any integer $x_a$.
For each $d\mid a$ consider all indices with
$d\mid F_i x_a+G_i$. If this collection is nonempty,
choose a rational root $-G_i/F_i$ of largest multiplicity
in it. Let $\cE_a$ contain all the indices in $\Omega$
with any of the chosen roots, including indices outside
the divisibility test. Ties may be resolved arbitrarily.
Then
\begin{equation}\label{eq:det}
 \sum_{a\sim A}\sum_{i\notin\cE_a}\sqrt{(a,F_i x_a+G_i)}
                          \pre A|\Omega|.
\end{equation}
\end{lem}

\begin{proof}
Write $b_x$ for the multiplicities at a given $(a,d)$
before removal and $m$ for their sum. If $m_{a,d}$ is
the number still satisfying the divisibility after removal,
then
\[
      m_{a,d}^2\le (m-\max_x b_x)^2
            \le m^2-\sum_x b_x^2,
\]
with a zero bound for an empty collection. Indeed,
$\sum b_x^2\le m\max b_x$. The last difference counts
ordered pairs with distinct roots. Every such pair satisfies
\[
              d\mid F_iG_j-F_jG_i,\qquad F_iG_j-F_jG_i\ne0 .
\]
Bound the left side of \eqref{eq:det} by
$\sum_{a\sim A}\sum_{d\mid a}\sqrt d\,m_{a,d}$.
Cauchy's inequality bounds its square by
\[
  \left(\sum_{a\sim A}\tau(a)\right)
  \sum_{\substack{i,j\\F_iG_j\ne F_jG_i}}
        \ \sum_{d\mid F_iG_j-F_jG_i} d
                     \sum_{\substack{a\sim A\\d\mid a}}1 .
\]
The inner two sums cost at most $2A$ times the divisor
function of a nonzero determinant of polynomial size.
Since $\sum_{a\sim A}\tau(a)\pre A$ and there are at
most $|\Omega|^2$ ordered pairs, taking the square root
gives \eqref{eq:det}.
\end{proof}

\subsect{The forms from the fourth moment}
Keep $s_0,t_0,u$ fixed. The integral in $I_{a,b}$ imposes
a relation on four signed differences. Put
$\sigma=(1,1,-1,-1)$ and let $\omega$ be a list of four
triples $(v_i,r_i,h_i)$ with
\[
  v_i\ne u,\qquad 0<|r_i|\le R_g,\qquad
  0\le h_i\le H,\qquad \sum_i\sigma_i r_i=0 ,
\]
where the $v_i$ are primes as before. There are
$O(U^4 R_g^3 H^4)$ such lists. Define
\begin{equation}\label{eq:FG}
  V=\prod_i v_i,\qquad F=\sum_i\sigma_i r_i V/v_i,\qquad
  G=\sum_i\sigma_i r_i h_i V/v_i.
\end{equation}
The part of the phase of modulus $a$ in the fourth power is
\begin{equation}\label{eq:J}
  \e_a\left(\frac{-c_s J_\omega(a)}{s_0 e_2 V b}\right),
      \qquad J_\omega(a)=\kappa_s F+G .
\end{equation}
For $a,b$ fixed, call a list admissible if all four triples
occur in \eqref{eq:T} with nonzero weight. In particular
\begin{equation}\label{eq:divr}
 r_i\mid e_1au-e_2 b v_i\ne0,\qquad (v_i,r_i)=1 .
\end{equation}
The difference is nonzero since $u\nmid e_2 b v_i$.
The order of fixing the variables matters here. We have
only $\pre1$ choices for $r_i$ once $a,b,v_i$ are fixed.

\begin{lem}\label{lem:root}
Fix $a,b$ and a rational number $x$ whose reduced numerator
and denominator are of polynomial size in $2QN$. The number
of admissible lists satisfying
\[
                xF+G=0,\qquad x+h_i\ne0\quad(1\le i\le4)
\]
is $\pre U^2H^2$. The same bound holds for admissible lists
with $F=G=0$.
\end{lem}

\begin{proof}
Write $x=P/L$ in lowest terms with $L>0$. Group equal
$v_i$ together. Multiplying
$\sum_i \sigma_i r_i(P+Lh_i)/v_i=0$ by the product of
the \emph{distinct} primes shows that in every group
$\cJ$ of prime $v$,
\begin{equation}\label{eq:rootcong}
            \sum_{i\in\cJ}\sigma_i r_i(P+Lh_i)\equiv0\bmod v .
\end{equation}
A singleton has $\pre H$ choices. Indeed, after choosing
$h_i$, the prime divides $P+Lh_i\ne0$, and we use
\eqref{eq:divr} for $r_i$. For a group of size $j\ge2$
with $v\nmid L$, choose $v$, the $r_i$ using
\eqref{eq:divr} and any $j-1$ frequencies. The last
frequency is determined modulo $v$ by \eqref{eq:rootcong},
so there are $O(1)$ choices as $H\le U$. This gives
$\pre UH^{j-1}$ choices for the group. When $v\mid L$
there are $\pre1$ such primes, so $\pre H^j$ suffices.
With $k$ groups of size at least two we obtain
$\pre U^k H^{4-k}\le U^2H^2$ up to the allowed loss,
since $k\le2$. The assertion for $F=G=0$ follows
by using $x=1$, since all $h_i\ge0$.
\end{proof}

There is another way to organise the count. Keep $a,b,x$
fixed and use only admissible triples with $P+Lh\ne0$.
In the product of the groups $\ZZ/v\ZZ$ indexed by the
primes, give $(v,r,h)$ the vector with coordinate
$r(P+Lh)\bmod v$ at $v$ and zeros elsewhere.
Equation~\eqref{eq:rootcong} equates two pair sums.
The zero vector occurs $\pre H$ times by the singleton
argument. For $v\nmid L$ each nonzero value occurs
$\pre1$ times. We may set coordinates with $v\mid L$
to zero throughout, adding $\pre H$ triples at zero.
There are $\pre UH$ triples in total and $\pre H$ on
each coordinate axis, including zero.

A pair sum of zero has $\pre H^2+UH$ representations
by ordered pairs. For a nonzero sum on one axis both
summands lie on that axis, and at least one is nonzero.
There are $\pre UH^2$ such pairs and $\pre H$
representations per sum. With two nonzero coordinates
the summands are determined up to order and multiplicity,
giving $\pre1$ representations per sum. The three
contributions to the number of equal pair sums are
therefore $\pre (H^2+UH)^2+UH^3+U^2H^2\ll U^2H^2$.
This count only needs $H\le U$ and $H<v\ll U$
in the size conditions on the primes.

For the roots excluded by $x+h_i\ne0$ the relation
$G=h_i F$ makes $J_\omega(a)$ a multiple of
$\kappa_s+h_i$. This is where the support condition on
$\gamma_{s,h_i}$ in Proposition~\ref{prop:block} will enter.

%% file: fourth.tex
\section{Completion in the second modulus}\label{sec:fourth}

We need a fourth moment that retains the factor $H^2$
in the count of exact coincidences. For all other terms,
a square root saving in $A$ will suffice, at a cost that
depends on the common prime divisors.

\begin{lem}\label{lem:four}
With the notation of \eqref{eq:holder}, for fixed $s_0,t_0,u$,
\begin{equation}\label{eq:moment}
 \sum_{a,b} I_{a,b}
   \pre ABt_0\left\{U^2H^2+
             U^4H^4R_g^3 A^{-1/2}(1+w A/B)\right\}.
\end{equation}
\end{lem}

\begin{proof}
Expand $I_{a,b}$ for each $z\bmod t_0$. The integral leaves
the lists \eqref{eq:FG}. We first give the estimate for
summing a fixed list over $b$, then decide which lists to
treat in this way.

\subsect{The progressions}
Fix $a,\omega,z$. We may impose all conditions independent
of $b$ at once. In particular every $\gamma_{s,h_i}$ is
constant here, and we need $(a,w u V)=1$. Each
$n_i=(e_1au-e_2 b v_i)/r_i$ must lie in $(N,2N]$,
which gives an interval constraint on $b$ for either sign of
$r_i$. Since $(e_1au,e_2 v_i)=1$, the equation forces
$(r_i,e_2 v_i)=1$. The conditions of integrality therefore
give, if compatible, one class modulo
$C=[|r_1|,|r_2|,|r_3|,|r_4|]$.
Also $(C,a)=1$ is necessary by \eqref{eq:diff}.

Pass to at most $w$ classes modulo $Cw$. This fixes
$b\bmod w$ and all $n_i\bmod w$, so the conditions
$(b,w)=1$, $(n_i,w)=1$ can be tested and the phases
of moduli $s_0,t_0$ in \eqref{eq:T} are constant. The
condition $(b,uV)=1$ takes a bounded number of further
progressions by inclusion-exclusion. Each step remains
coprime to $a$ and we retain $(b,a)=1$. The product
$uV$ has at most five distinct prime factors.
For each inclusion-exclusion divisor we have at most
$w$ progressions of step at least $Cw$. Their total
number of terms before testing $(b,a)=1$ is therefore
$O(B+w)$, counted with multiplicity.
These conditions suffice by the converse following
\eqref{eq:diff}.

On a progression of $K$ consecutive terms with step
coprime to $a$, the remaining phase \eqref{eq:J} has sum
over $(b,a)=1$ bounded in absolute value by
\begin{equation}\label{eq:weil}
        \ll (1+K/a)\tau(a)\log(2a)
                    \sqrt{a(a,J_\omega(a))}.
\end{equation}
To see this, split into full periods and one remainder.
The normalized additive Fourier coefficients of the
remainder on the progression have sum of absolute values
$O(\log(2a))$ by the geometric sum. Since the step is
invertible, changing the summation variable to $b\bmod a$
gives complete Kloosterman sums. We use the
Weil--Estermann bound \cite[Corollary~11.12]{IK}
in the form stated in \cite[Lemma~2.4]{PascadiFractions},
\[
 \abs{\sum_{x\bmod a}^{*}\e_a(j/x+\ell x)}
        \ll \tau(a)\sqrt{a(a,j,\ell)} .
\]
Here and below a star on residue classes restricts the sum
to units. The inverse coefficient $j$ is a unit times
$J_\omega(a)$. Thus $(a,j,\ell)\le(a,J_\omega(a))$
for every $\ell$, giving \eqref{eq:weil} even when
$a\mid J_\omega(a)$. For $a=1$ use the trivial bound.
After summing over the progressions, the cost is
\begin{equation}\label{eq:bcomplete}
             \pre (w+B/A)\sqrt A\,\sqrt{(a,J_\omega(a))}.
\end{equation}

\subsect{Allocation of the lists}
The lists with $F=G=0$ contribute $\pre ABU^2H^2$ for
each $z$ by Lemma~\ref{lem:root}. If $F=0$ and $G\ne0$,
use \eqref{eq:bcomplete} and \eqref{eq:gcd} with $j=G$.

Consider next $F\ne0$ and $G=h_jF$ for at least one $j$.
The support of $\gamma_{s,h_j}$ gives
\[
  \sqrt{(a,J_\omega(a))}
   =\sqrt{(a,(\kappa_s+h_j)F)}
      \le H^{1/2}\sqrt{(a,F)}.
\]
There are only $O(U^4 R_g^3 H^3)$ candidate lists of
this kind. Indeed, for each $j$ fix all frequencies but one
of index $i\ne j$. The identity $G=h_jF$ determines
$h_i$ since $r_i\ne0$. Thus applying \eqref{eq:gcd} to $F$
pays for the greatest common divisor, and the
saving of $H$ in the number of lists covers the factor
$H^{1/2}$.

For the remaining $F\ne0$, apply Lemma~\ref{lem:det}
with $x_a=\kappa_{s_0a}$ to the whole list of candidates
before any admissibility conditions in $a,b$. Extend the
translations arbitrarily at unused indices. For each $a$
there are at most $\tau(a)$ selected roots, each of
polynomial height, and all their lists satisfy $x+h_i\ne0$
at the selected root $x$. Count the admissible ones
for each $a,b$ by Lemma~\ref{lem:root}. This costs
$\pre ABU^2 H^2$ for each $z$.

The choice of the remaining lists depends on $a$ but is
independent of $b$. We may use \eqref{eq:bcomplete} for
each, and \eqref{eq:det} bounds the sum of the square roots
of the greatest common divisors by $\pre A U^4R_g^3 H^4$.
This also bounds their total in the two previous cases
treated by completion. We conclude by multiplying by
$(w+B/A)\sqrt A$ and summing over the $t_0$ choices
of $z$.
\end{proof}

Taking the selected roots only after testing the equations
for $n_i$ would invalidate the completion on the other
lists. Conversely, counting all $r_i$ by their range
before using \eqref{eq:divr} would enlarge the first
term of \eqref{eq:moment}.

\subsect{Prime powers in the complete sum}
The modulus $a$ in \eqref{eq:weil} may contain repeated
prime factors and $J_\omega(a)$ may share them. Here is the passage from
Weil's prime modulus bound to the estimate used above.
Write $S(a;j,\ell)$ for the complete sum with phase
$j/x+\ell x$. The Chinese remainder theorem splits it
over prime powers, multiplying the two coefficients at each
factor by a unit. For $a=p^k$ and $g=(a,j,\ell)<a$,
each unit modulo $a/g$ has $g$ lifts, giving
$S(a;j,\ell)=gS(a/g;j/g,\ell/g)$.
For $g=a$ use $|S|\le a$. After reducing, relabel the
modulus $p^k$. One of the coefficients is now a unit,
so by inversion we may take $j$ to be a unit. For $k=1$ the bound is $2\sqrt p$ by
\cite[Theorem~1]{Harcos} when $p$ is odd and $\ell$ is a
unit. The case $p=2$ is immediate and for $p\mid\ell$
the sum is $-1$.

Let $k\ge2$ and write $a=m^2r$ with
$m=p^{\lfloor k/2\rfloor}$ and $r\in\{1,p\}$.
Average over the permutations $x\mapsto x(1+mz)$ of
the units. As $a\mid m^3$, the inverse multiplier is
$1-mz+m^2z^2\bmod a$. Thus each original summand is
multiplied in the average by
\[
  \frac1{mr}\sum_{z\bmod mr}
          \e_{mr}((\ell x-j/x)z)\e_r((j/x)z^2).
\]
Translation by $r$ forces $\ell x^2\equiv j\bmod m$.
The average then reduces to one modulo $r$ with squared
absolute value at most $c/r$, where $c=(2,p)$. Indeed,
on squaring, the sum over $z$ at difference $h$ vanishes
unless $r\mid2h$.

If there is a root $y$ then $\ell$ is a unit. Every root
$x$ satisfies $m\mid(x-y)(x+y)$. As a common divisor of
the two factors divides $2y$, we have $2x\equiv\pm2y\bmod m$.
Hence there are at most $2c$ classes of roots, each with
$mr$ lifts. We get
\[
          |S(a;j,\ell)|\le 2c\,mr\sqrt{c/r}=2c\sqrt{ca}.
\]
This is at most $(k+1)\sqrt a$ for odd $p$ and for
$p=2$, $k\ge5$. At $a=4,8,16$ use $|S|\le a$.
Restoring $g$ costs $\sqrt g$ relative to $\sqrt a$,
and $\tau(a/g)\le\tau(a)$.
Multiplication gives $\tau(a)\sqrt{a(a,j,\ell)}$ for
general $a$.

%% file: completion.tex
\section{Summing the common prime powers}\label{sec:completion}

We finish Proposition~\ref{prop:block}. The two factors
$P_{s_0}$ and $P_{t_0}$ in \eqref{eq:holder} mean that
we cannot simply average the loss at shared primes as
if the outer weights were bounded. The choice
$s_0\ge t_0$ will now be useful.

Insert \eqref{eq:spacing} and \eqref{eq:moment} into
\eqref{eq:holder} and sum over $u$. After division by
$(QUH)^2$, the contribution for fixed $s_0,t_0$ is
\begin{align}
 \pre\frac{P_{s_0}P_{t_0}}{Q}\frac{E^{1/4}}{\sqrt{s_0t_0}}
 \bigg\{&
       \left(\frac{R_g t_0}{U^2 H^3}\right)^{1/4} \notag\\
   &+ R_g t_0^{1/4}(s_0/Q)^{1/8}
                        (1+w A/B)^{1/4} H^{-1/4}\bigg\}.   \label{eq:joint}
\end{align}
Here $w A/B=t_0^2/g\ge1$ and $R_g=R/g$.
Since $H\le R$ and $s_0\ge t_0$,
\[
                 E\ll g s_0/t_0+s_0 H/Q .
\]
In the first term of \eqref{eq:joint} we use
\[
        \frac{E^{1/4}(t_0/g)^{1/4}}{\sqrt{s_0t_0}}\ll1 .
\]
For the second, the two terms in the bound for $E$ give
\[
 \frac{E^{1/4}s_0^{1/8}t_0^{3/4}}{\sqrt{s_0t_0}\,g^{5/4}}
      \ll s_0^{-1/8}+s_0^{1/8}(H/Q)^{1/4}\ll1,
\]
where the last estimate uses $s_0\le2Q$ and $H\le\sqrt Q$.

Finally
\begin{equation}\label{eq:rad}
   \sum_{\substack{i,j\le2Q\\\rad(i)=\rad(j)}}P_iP_j\pre Q .
\end{equation}
For fixed $i$ and any $\eta>0$, the number of such $j$
is at most
\[
      (2Q)^\eta\prod_{p\mid i}(1-p^{-\eta})^{-1}
                      \ll_\eta Q^{2\eta}.
\]
Indeed each factor is $\le p^\eta$ for all sufficiently
large primes in terms of $\eta$, and the remaining product
is bounded in terms of $\eta$. Apply
$2P_iP_j\le P_i^2+P_j^2$ and use
$\sum_i P_i^2=\sum_s \tau(s)|\lambda_s|^2\pre Q$.
This proves \eqref{eq:rad}.

One can also count the $j$ without an Euler product.
Fix an integer $k\ge1$ and write $j=b^k d$ with $d$
free of $k$th powers. Since every prime of $d$ divides
$i$, we have $d\mid i^k$. There are at most
$(2Q)^{1/k}\tau(i^k)$ choices for $j$. First take $k$
large and then apply the divisor bound for this fixed $k$.

Including the terms set aside after \eqref{eq:W}, we obtain
\[
  \frac{W}{(QUH)^2}\pre
     \frac{1+N/Q}{U}
          +\left(\frac{R}{U^2 H^3}\right)^{1/4}
          + R Q^{-1/8} H^{-1/4}.
\]
With $R=4QU/N$, taking square roots in \eqref{eq:cauchy}
gives \eqref{eq:bnd}.

%% file: denominators.tex
\section{The cost of a small reduced denominator}\label{sec:denominators}

To prove Theorem~\ref{th:free} we first use the block
estimate with one frequency. Applying it alone at every
reduced denominator would lose part of the saving for
small denominators. In that range we use the additive
large sieve.

\subsect{Two bounds for a unit numerator}
For a sequence $\alpha$ supported on $m\sim Y$, put
\[
  B_d(\alpha)=\max_{(b,d)=1,\,I'}
     \abs{\sum_{\substack{m\in I'\\(m,d)=1}}\alpha_m\e_d(b/m)},
       \qquad I'\subset(Y,2Y] .
\]
Throughout this section $Y,W\ge1/2$ and $\pre$ here
allows a factor $(2+YW)^\eta$ for every $\eta>0$.
We claim that
\begin{equation}\label{eq:unit}
 \left(\sum_{d\sim W} B_d(\alpha)^2\right)^{1/2}
 \pre \sqrt{WY}\,\norm{\alpha}_2
       \left(W^{-1/80}(W/Y)^{1/5}+W^{-1/32}\right).
\end{equation}
Bounded values of either scale are immediate by Cauchy's
inequality, as is the case $T=W/Y\ge W^{1/16}$.
Otherwise use $Q=W,N=Y$ in Proposition~\ref{prop:block}
with $H=1$, $\kappa_s=1$, only $h=0$ retained and
$c_s$ chosen to realize each maximum. By homogeneity
and duality we obtain, after division by
$\sqrt{WY}\,\norm{\alpha}_2$ for $\alpha\ne0$, the bound
\begin{equation}\label{eq:unitU}
   \pre ((1+1/T)/U)^{1/2}
       +(T/U)^{1/8}+(TU)^{1/2}W^{-1/16}.
\end{equation}
Take
\[
       U=(\log(2WY))^4
              \max\{W^{1/10}T^{-3/5},W^{1/16}/T\}.
\]
This choice meets the size conditions, including $4TU\ge1$.
For $T\ge1$ the first term of \eqref{eq:unitU} is
$O((T/U)^{1/8})$. For $T<1$ it is $O(W^{-1/32})$.
The second term is at most a constant times
$W^{-1/80}T^{1/5}$, and the two choices in $U$ give the
two terms in \eqref{eq:unit} for the last term.

For the second bound we keep track of the logarithmic loss.
We claim
\begin{equation}\label{eq:unitsieve}
 \left(\sum_{d\sim W} B_d(\alpha)^2\right)^{1/2}
 \ll_\eta W^\eta\log(2+Y)\sqrt{Y+W^2}\,\norm{\alpha}_2 .
\end{equation}
It suffices by the common interval argument to omit $I'$,
saving the logarithm on the right. Put
$Z(\theta)=\sum_m\alpha_m\e(m\theta)$.
The additive Fourier coefficients modulo $d$ of the kernel
$\indc{(m,d)=1}\e_d(b/m)$, extended by zero off the units,
are bounded by $\tau(d)/\sqrt d$ by the Weil--Estermann
bound, since $(b,d)=1$. Group frequencies by their
reduced denominator $l\mid d$, including $l=1$.
Cauchy's inequality over the divisors and then over the
reduced residues gives for the full interval
\[
 \max_{(b,d)=1}\abs{\sum_{(m,d)=1}\alpha_m\e_d(b/m)}^2
       \ll \tau(d)^3\sum_{l\mid d}\frac lW
                       \sum_{v\bmod l}^{*}|Z(v/l)|^2,
\]
including $0/1$. Each $l$ occurs $O(W/l)$ times. The
distinct reduced fractions with $l\le2W$ have spacing
at least $(2W)^{-2}$ on $\T$.

Here is the form of the additive large sieve we need
(cf.\ \cite{MV}). Centre arcs of length $(2W)^{-2}$
at the fractions. Their interiors are disjoint. As in
\eqref{eq:sample}, bound $|Z|^2$ at each centre by its
average on the arc plus the integral of the absolute
derivative. Parseval gives
\[
  \sum_{l\le2W}\sum_{v\bmod l}^{*}|Z(v/l)|^2
  \le 4W^2\norm{\alpha}_2^2+2\norm{Z}_2\norm{Z'}_2
  \le (4W^2+8\pi Y)\norm{\alpha}_2^2 .
\]
This proves \eqref{eq:unitsieve} after restoring the intervals.

After normalization, the two terms in \eqref{eq:unitsieve}
are $W^{-1/2}$ and $(W/Y)^{1/2}$ up to the allowed losses.
Use
\[
        \min\{W^{-1/32},(W/Y)^{1/2}\}\le Y^{-1/34},
\]
by splitting at $W=Y^{16/17}$. Combining the estimates yields
\begin{equation}\label{eq:unitboth}
 \left(\sum_{d\sim W} B_d(\alpha)^2\right)^{1/2}
   \pre\sqrt{WY}\,\norm{\alpha}_2
       \left(W^{-1/80}(W/Y)^{1/5}+Y^{-1/34}+W^{-1/2}\right).
\end{equation}

\subsect{Multiples of the reduced denominator}
Return to $Q,N$. Write the fraction in
Theorem~\ref{th:free} in reduced form $b'/d$, where $d\mid q$.
Among $n$ coprime to $d$, impose $(n,q/d)=1$ by M\"obius
inversion. A divisor $g\mid q/d$ can contribute only if
$(g,d)=1$, $g\le2N$. Write
\[
         n=gm,\qquad \beta^{(g)}_m=\beta_{gm},\qquad Y=N/g.
\]
The new numerator $b'/g\bmod d$ is a unit. Thus fixing
$g$ and $d$ gives at most $B_d(\beta^{(g)})$ in absolute
value.

Cover $d\ge D_0$ by dyads $d\sim W$ with $W\ge D_0/2$.
For fixed $g,W$ bound the squared maximum by the sum of
squares over the possible $d$. There are $O(Q/(gW))$
multiples $q\sim Q$ of $gd$, and $gW\le2Q$ is necessary.
By Minkowski's inequality we can sum the resulting norms
over $g$ and the dyads $W$. By \eqref{eq:unitboth} the
contribution for fixed $g,W$ is
\begin{equation}\label{eq:lift}
 \pre \frac{\sqrt{QN}}{g}\norm{\beta^{(g)}}_2
   \left\{ W^{-1/80}(Wg/N)^{1/5}
                +(N/g)^{-1/34}+D_0^{-1/2}\right\}.
\end{equation}
The first term in braces is
$g^{1/80}(gW)^{3/16}N^{-1/5}\ll
g^{1/80} Q^{-1/80}(Q/N)^{1/5}$. Finally
\[
   \sum_g g^{-1+1/34}\norm{\beta^{(g)}}_2
     \ll\left(\sum_g\norm{\beta^{(g)}}_2^2\right)^{1/2}
     =\left(\sum_n\tau(n)|\beta_n|^2\right)^{1/2}
     \pre\norm{\beta}_2 .
\]
This proves \eqref{eq:free}.

Alternatively, apply Cauchy's inequality to the sum over
$g$ at each $q$ before taking the maximum. The square
of the maximum in \eqref{eq:free} is bounded by
\[
    \tau(q)\sum_{\substack{gd\mid q,\,d\ge D_0\\g\le2N}}
                       B_d(\beta^{(g)})^2 .
\]
Indeed each choice of $b$ uses one $d$ and at most
$\tau(q)$ divisors $g$. In the resulting sum over $q$
the bound for each $g,W$ is the square of
\eqref{eq:lift}, up to the allowed losses. Each term in
braces grows by at most a factor $O(g)$ compared with
\eqref{eq:free}. The factor $g^{-2}$ absorbs this cost
after squaring. It remains to sum
$\norm{\beta^{(g)}}_2^2$ as above.

%% file: phases.tex
\section{Removing one rational frequency}\label{sec:phases}

We return to the product $mn$ and use the notation of
Section~\ref{sec:distribution}. The following separation
works for every size of the modulus. It leaves a block
estimate to prove only when $Q$ is comparable to or larger
than $M$.

Assume $\norm{\beta}_2\le\sqrt N$, $M\ge X^{37/76}$ and
$1\le Q\le X$. Choose $I,J,\xi,c$ at each $q\sim Q$.
For $(n,q)=1$, additive orthogonality followed by averaging
over the units gives
\[
  \Delta_q(mn;c)=\frac1q\sum_{k\bmod q}\e_q(-km)
       \left(\e_q(ck/n)-\frac{\mu(d_q(k))}{\ph(d_q(k))}\right).
\]
Indeed the projection of the units modulo $q$ to the
units modulo $d_q(k)$ is uniform, and the sum of a primitive
additive character over the latter units is $\mu(d_q(k))$.
For $(n,q)>1$ both original terms vanish. Thus with
\[
    W_q(k)=q^{-1}\sum_{m\in J}\e((\xi-k/q)m),\qquad
    B_q(I)=\sum_{\substack{n\in I\\(n,q)=1}}\beta_n
\]
we have the exact expansion
\begin{equation}\label{eq:full}
   S_q=\sum_{k\bmod q}W_q(k)
          \left(K_q(ck;I)-\frac{\mu(d_q(k))}{\ph(d_q(k))}B_q(I)\right).
\end{equation}
In what follows we measure a contribution $F$ by
$\cM_Q(F)/X$.

\subsect{Small denominators}
The frequency in \eqref{eq:rational}, when present in
\eqref{eq:full}, gives exactly $L_q$. All other $k/q$
with reduced denominator at most $D$ are at distance greater
than $\sqrt D/M$ from $\xi$ and spaced at least $D^{-2}$
apart. By the geometric sum their total weight satisfies
\[
     \sum |W_q(k)|\ll \frac M{q\sqrt D}
                             +\frac{D^2\log(2D)}q .
\]
Indeed the closest such point costs the first term and
the successive distances from the second onwards are
$\gg jD^{-2}$ at rank $j$. Since $\sum|\beta_n|\ll N$,
their contribution after normalization is
$\pre D^{-1/2}+D^2/M$.

One can also work separately at each $d\mid q$, $d\le D$.
At most one of the fractions with denominator $d$ lies
at distance less than $1/(2d)$ from $\xi$. Outside the
window \eqref{eq:rational} this one costs at most
$M/(q\sqrt D)$, and each other fraction costs at most
$d/q$. Thus $\tau(q)(M/\sqrt D+D^2)/q$ suffices for the
sum of absolute weights, with the same final exponents.

\subsect{The closest point and the sparse frequencies}
Let $\kappa_q$ be a nearest integer to $q\xi$, using any
real representative. Put $k=\kappa_q+h\bmod q$, taking
$-q/2<h\le q/2$. For $h\ne0$ group the indices by
$H\le |h|<2H$ and sign, with $H$ a power of two.
The triangle inequality on $\T$ gives
$q\|\xi-k/q\|_{\T}\ge |h|-1/2$ even in a tie.
The geometric sum gives
\begin{equation}\label{eq:weights}
   |W_q(\kappa_q)|\ll M/Q,\qquad
   |W_q(k)|\ll\min(M/Q,1/H)\quad(h\ne0).
\end{equation}
In particular $\sum_{k\bmod q}|W_q(k)|\ll M/Q+\log(2Q)$.
For $d_q(k)>D$ all terms with $B_q(I)$ in \eqref{eq:full}
therefore cost $\pre (1+Q/M)/D$ after normalization,
using $\ph(d)^{-1}\le\tau(d)/d$.

For the inverse sums with $d_q(k)>D$ first take $h=0$,
and in each signed block take the $k$ with $(k,q)>H$.
Each possible greatest common divisor greater than $H$
occurs at most once in the block. The number of selected
frequencies per modulus is thus $\pre1$. Using $M/Q$
for the weight and Theorem~\ref{th:free} on the largest
inverse sum at each modulus gives a total cost
\begin{equation}\label{eq:sparse}
       \pre Q^{-1/80}(Q/N)^{1/5}+N^{-1/34}+D^{-1/2}.
\end{equation}
When $2Q\le D$ there is nothing to estimate in this step.

\subsect{The remaining blocks}
Let $M'=\min(M,Q)$ and $Z=Q/M'\ge1$, $T=Q/N$.
Put $R=4TU$ and $U_*=\min(U,TU,\sqrt Q)$ for an admissible
choice of $U$ in Proposition~\ref{prop:block}. For
$H\le U_*$ translate the signed block to $[0,H]$,
absorbing its initial point in the shift. Remove unwanted
terms by zero weights. By \eqref{eq:weights} the remaining
weights are bounded by $O(\min(1/Z,1/H))$. Since
$(k,q)\le H$, Proposition~\ref{prop:block} and duality
in $\lambda_s$ give a normalized cost
\begin{align}
  \pre\frac{M'}M Z\min(H/Z,1)
  \bigg\{&((1+1/T)/U)^{1/2}+(T/(UH^3))^{1/8} \notag\\
             &+(TU)^{1/2}Q^{-1/16}H^{-1/8}\bigg\}.   \label{eq:smblocks}
\end{align}
The intervals $I,J$ cause no difficulty since $I$ is allowed
in the proposition and $J$ occurs only in the weights.

For $H>U_*$ use Cauchy's inequality and Parseval. At each
modulus,
\[
   \sum_{k\bmod q}|K_q(ck;I)|^2
       \le q(1+N/q)\norm{\beta}_2^2 .
\]
In fact, inversion permutes the units and each residue of
$n$ occurs at most $1+N/q$ times. The $\ell^2$ norm of
the weights on the block is $O(H^{-1/2})$. The resulting
normalized cost is
\begin{equation}\label{eq:tail}
              \ll \frac{M'}M Z\sqrt{(1+T)/H}.
\end{equation}
Only $O(\log(2Q))$ signed blocks occur. All the preceding
estimates hold for independent choices at individual
moduli. For any $\eps'>0$ we can approach each
supremum within $\eps'$ simultaneously on this finite
set of moduli. Letting $\eps'$ tend to zero gives the
bound with the supremum inside the second moment.

%% file: levels.tex
\section{Exponents and product cutoffs}\label{sec:levels}

For the large moduli, the two decreasing powers of $H$
inside the braces in \eqref{eq:smblocks} must be balanced
at $H=Z$. For smaller moduli only the closest frequency to
$q\xi$ can keep a large weight.

\subsect{The range with $Q\ge M$}
Assume the hypotheses of \eqref{eq:triangle}. Thus $M'=M$.
Choose
\[
  U=Q^{1/10}T^{-3/5}Z^{-2/5},\qquad
  E_0=Q^{-1/80}T^{1/5}Z^{27/40}
        =\left(\frac{Q^{69}}{M^{54}N^{16}}\right)^{1/80}.
\]
Write $t=\log T/\log Q$, $z=\log Z/\log Q$,
$u=\log U/\log Q$ and $v=\log U_*/\log Q$. Then
\[
    z\ge0,\quad 16t+54z\le1,\quad 39z-37t\le2,\qquad
    u=1/10-3t/5-2z/5,\quad v=\min(u,t+u,1/2).
\]
The three inequalities describe a triangle. At its vertices
we record $u,v$ and the exponents to base $Q$ of the first
term of \eqref{eq:smblocks} with $\min(H/Z,1)$ replaced by
one, the tail \eqref{eq:tail} at $H=U_*$ and $E_0$.
For the first two costs we suppress a factor at most $\sqrt2$.
\[
\begin{array}{@{}rrrrrrr@{}}
 \toprule
 t&z&u&v&z+\tfrac12\max(0,-t)-\tfrac u2&
 z+\tfrac12\max(0,t)-\tfrac v2&\log_Q E_0\\
 \midrule
 -2/37&0&49/370&29/370&-29/740&-29/740&-69/2960\\
 1/16&0&1/16&1/16&-1/32&0&0\\
 -1/38&1/38&2/19&3/38&-1/76&-1/76&0\\
 \bottomrule
\end{array}
\]
At the three vertices $v\ge z$, hence $U_*\ge Z$ by
concavity of $v$. The choice of $U$
meets the hypotheses of Proposition~\ref{prop:block}
for large $X$. The two cost exponents are convex and
$\log_Q E_0$ is affine, so both costs are $O(E_0)$.
The two other terms in \eqref{eq:smblocks}, including
the factor $Z\min(H/Z,1)$, attain their maxima over real
$H\ge1$ at $H=Z$. Substitution gives
\[
    Z(T/(UZ^3))^{1/8}
      = Z(TU)^{1/2}Q^{-1/16}Z^{-1/8}=E_0.
\]

For \eqref{eq:sparse}, the first term is at most $E_0$
and absorbs the second, since $N\le Q^{39/37}\le Q^{255/232}$.
Also $E_0\ge Q^{-69/2960}$, $Q\le X^{16/31}$ and
$Z\le Q^{1/38}$ by the same vertices. Thus
\[
      D^{-1/2}+D^2/M+(1+Z)/D\ll E_0 .
\]
This handles all terms in Section~\ref{sec:phases} and
proves \eqref{eq:triangle}.

\subsect{How the estimate varies with the length of the interval}
Assume \eqref{eq:cumrange} with $Q_0\ge1$. Put
$\theta=\log Q_0/\log X$ and
\begin{equation}\label{eq:omega}
 \omega=\min\left\{
   \frac{16+38\mu_0-69\theta}{80},\
   \frac{16(1-\mu_0)-15\theta}{80},\
   \frac{76\mu_0-37}{78},\
   \frac{1-\mu_0}{34}\right\}.
\end{equation}
This is bounded below by a positive constant depending
only on $\eps$. For the second term use
$15(16+38\mu_0)/69\le16(1-\mu_0)$ when $\mu_0\le16/31$.
We have $\omega\le39/(76\cdot34)<1/64$.
For $1\le K\le X^\omega$ and $1\le Q\le Q_0$ we claim
\begin{equation}\label{eq:shorter}
 \cM_Q(S-L)\pre X^{1-\omega}K^{-13/40}
                          \frac{\norm{\beta}_2}{\sqrt N}
        \qquad\text{if } |J|\le M/K ,
\end{equation}
where $|J|$ denotes interval length. The rational
approximation in \eqref{eq:rational} still uses $M$.
This will allow us to split the interval into many pieces
at a moving boundary. In particular $K=1$ suffices for
\eqref{eq:cum} on rectangles, after summing dyads.
The term at $q=1$ is zero.

By homogeneity take $\norm{\beta}_2=\sqrt N$.
Write $P=M/K$. Since $K\le X^\omega$ we have $P\ge1$.
Thus $J$ contains at most $P+1\le2P$ integers.
Using the third, first and second entries of
\eqref{eq:omega} in that order gives
\begin{equation}\label{eq:room}
  M\ge N^{37/39}X^{2\omega},\qquad
  Q^{69}\le M^{54}N^{16}X^{-80\omega},\qquad
  Q^{15}\le N^{16}X^{-80\omega}.
\end{equation}
The small denominators other than the local term and
the large-denominator Ramanujan terms cost
$\pre D^{-1/2}+D^2/M+(1+Q/M)/D\ll X^{-1/32}$
after normalization, since $Q/M\le X^{1/76}$.
This suffices as $53\omega/40<1/32$.
For \eqref{eq:sparse} one can use the weight $P/Q$,
so the cost is
\[
  \pre K^{-1}\left\{(Q^{15}/N^{16})^{1/80}
                +N^{-1/34}+D^{-1/2}\right\}\ll K^{-1}X^{-\omega}.
\]

In the remaining blocks \eqref{eq:smblocks} and
\eqref{eq:tail} hold with $M'=\min(P,Q)$, keeping $M$
in the denominator of $M'/M$. This follows from
\eqref{eq:weights} with $P$ in place of $M$, irrespective
of the location of $J$. If $Q\ge P$, we may apply the
triangle calculation with lengths $P,N$. Indeed
$P\ge N^{37/39}$, which says $P\ge(PN)^{37/76}$, and
$Q^{69}/(P^{54}N^{16})\le K^{54}X^{-80\omega}\le1$.
The cost relative to $X$ is
\[
       \pre \frac PM\left(\frac{Q^{69}}{P^{54}N^{16}}\right)^{1/80}
                    \le X^{-\omega}K^{-13/40}.
\]
If $N^{37/39}\le Q<P$, use the lengths $Q,N$ to get
a cost $\pre(Q/M)(Q^{15}/N^{16})^{1/80}
\le K^{-1}X^{-\omega}$.
If $Q<N^{37/39}$, the weights away from the nearest
point have total mass $O(\log(2Q))$. The cost is then
$\pre Q/M\le X^{-2\omega}$. This proves \eqref{eq:shorter}.

For $D_q$ and $\mu_0>16/31$ we have
$Q_0\le MX^{-\eps}$ under the same restriction on $Q_0$.
For each $n$ coprime to $q$ we compare one count of an
interval in a reduced class with its average over such
classes, at a cost at most one. This remains true with
an upper bound on $m$ depending on $n$. Indeed the complete
periods cancel and each reduced class occurs zero or one
time in the remaining interval. Thus each discrepancy is
$O(N)$ and both terms on the left of \eqref{eq:cum} are
$O(Q_0 N)$, giving the claimed untwisted extension.

\subsect{Disjoint intervals}
Consider several rectangles $J_i\times I_i$ at each $q$
with $|J_i|\le M/K$. Suppose the $I_i$ are disjoint at
each $q$. Write $E_{q,i}$ for the corresponding corrected
sums $S_q-L_q$. Then
\begin{equation}\label{eq:disjoint}
     \left(Q\sum_{q\sim Q}\sum_i|E_{q,i}|^2\right)^{1/2}
                  \pre X^{1-\omega}K^{-13/40}.
\end{equation}
Embed the integers of $(N,2N]$ in an interval of integers
of length a power of two, and bisect successively.
Take the maximal nodes of the resulting tree contained
in $I_i$. They cover the integers of $I_i$. At each depth
there are at most two, since the parent of each nonroot
node crosses one of the two ends of $I_i$. Use Cauchy's
inequality on these $O(\log(2N))$ nodes.
For one node $V$, at each $q$ at most one $i$ uses $V$.
We may therefore apply \eqref{eq:shorter} to the common
sequence $\beta\ind_V$, retaining the choices of $J_i$
and omitting the moduli where $V$ is unused. At each
depth the squares of the norms $\norm{\beta\ind_V}_2$
sum to at most $N$. Summing the depths proves
\eqref{eq:disjoint}.

\subsect{A moving boundary}
Allow the additional condition $m\le h(n)$ for any
monotone real function, chosen separately at each $q$.
In \eqref{eq:local} take the sum on $m$ inside the sum
on $n$, with the same condition. We prove
\begin{equation}\label{eq:monotone}
                   \cM_Q(S-L)\pre X^{1-40\omega/47}.
\end{equation}
Both directions of monotonicity are allowed. The product
cutoff corresponds to $h(n)=y/n$ for $y\ge0$. For $y<0$
both sums are empty.

Choose $K$ a power of two with
$X^{40\omega/47}/2<K\le X^{40\omega/47}$ and split
$J$ into $K$ consecutive pieces of equal length.
For each $n$ the pieces entirely allowed form a prefix,
followed by at most one partially allowed piece. Decompose
the prefix into maximal nodes of the binary tree on the
pieces. At each depth there is at most one selected node
per $n$. For a given node to be selected, the endpoint
of the prefix must reach its right end but stay short of
the end of its parent, with the root treated separately.
Thus by monotonicity the sets of $n$ at any fixed depth
are disjoint intervals.

At depth $j$, the $2^j$ candidate nodes have lengths
at most $M/2^j$. Apply \eqref{eq:disjoint} with $2^j$ in
place of $K$. Cauchy's inequality over the nodes gives a
total at this depth $\pre X^{1-\omega}(2^j)^{7/40}$.

For the partially allowed pieces the corresponding intervals
of $n$ are again disjoint. Bound the congruence term on
these pieces by the full counts on the associated rectangles
with coefficients $|\beta_n|$. The differences from their
unit averages satisfy \eqref{eq:disjoint} at frequency
zero with this new common sequence. This costs
$\pre X^{1-\omega}K^{7/40}$ after Cauchy's inequality.
At each $q$, the averages on the full rectangles, the
subtracted averages on the partial pieces and the local
terms together are in absolute value at most
\[
       \ll\frac{M/K+1}{\ph(q)}\sum_{n\in I}|\beta_n|
                  \ll\frac{X/K+N}{\ph(q)}
\]
by disjointness. Here $q/\ph(q)\ll\log(2q)$ follows
from $q/\ph(q)\le\zeta(2)\sum_{d\mid q}1/d$.
The resulting total is
\[
   \cM_Q(S-L)\pre X^{1-\omega}K^{7/40}+X/K+N
                      \ll X^{1-40\omega/47}.
\]
This proves \eqref{eq:monotone}. Summing dyads and absorbing
the losses into the positive margin proves
Theorem~\ref{th:general}.

%% file: conductors.tex
\section{From additive denominators to conductors}\label{sec:conductors}

The local term in \eqref{eq:local} is effective for one
phase. Integrating an estimate for this term against the
absolute Fourier mass of a weight can be costly. We give
a comparison which requires only the $\ell^2$ norm of the
weight. It also identifies the part of the problem for two
general sequences that remains at $Q$ just above $\sqrt X$.

Let $\alpha_q=(\alpha_{q,m})_{m\sim M}$ be arbitrary for
each $q$. Let $\cR_q$ be the rectangle $J\times I$ with
an optional condition $m\le h(n)$ for a monotone real
function $h$. The domain and the reduced class $c$ may
also depend on $q$. For $F\ge1$ put
\[
  \Delta_{q,F}(l;c)=\indc{l\equiv c\bmod q}
          -\frac1{\ph(q)}
             \sum_{\substack{\chi\bmod q\\ \mathrm{cond}(\chi)\le F}}
                  \ov{\chi(c)}\chi(l).
\]
Here $\mathrm{cond}(\chi)$ denotes the conductor. We extend
all characters by zero off the units at their stated
modulus. In particular $\Delta_{q,1}=\Delta_q$. For an additive
cutoff $D_1$ define the two sums
\begin{align}
 C_q(F)&=\sum_{(m,n)\in\cR_q}\alpha_{q,m}\beta_n
                                 \Delta_{q,F}(mn;c),          \label{eq:C}\\
 H_q(D_1)&=\frac1q\sum_{\substack{k\bmod q\\d_q(k)> D_1}}
           \sum_{\substack{(m,n)\in\cR_q\\(n,q)=1}}
              \alpha_{q,m}\beta_n \e_q(k(c/n-m)).             \label{eq:H}
\end{align}
The second sum has no Ramanujan subtraction. Write
$\cL=\log(2X)$.

\begin{prop}\label{prop:transfer}
Suppose $\norm{\alpha_q}_2\le\sqrt M$,
$\norm{\beta}_2\le\sqrt N$ and
\begin{equation}\label{eq:transrange}
 \frac{37}{76}\le\mu_0\le\frac{16}{31},\qquad
 1\le Q\le X^{(16+38\mu_0)/69}.
\end{equation}
For $1\le F\le X^{1/64}$ and $X^{1/16}\le D_1\le X$,
\begin{equation}\label{eq:transfer}
 \frac{\cM_Q(C(F)-H(D_1))}{X}
   \ll \cL^{B}\left(F^{-1/2}
               +\sqrt{(1+Q/M)D_1/N}\right)+X^{-1/100}
\end{equation}
for an absolute constant $B$.
\end{prop}

For example, take $M=N=\sqrt X$, $Q\le X^{35/69}$,
$0<\sigma<1/10$ and $D_1=X^{1/2-1/138-\sigma/2}$.
Then $(1+Q/M)D_1/N\le2X^{-\sigma/2}$. Every frequency
left in \eqref{eq:H} satisfies
\[
                       (k,q)<X^{1/69+\sigma}
\]
as soon as $X^{\sigma/2}\ge2$, since $(k,q)<2Q/D_1$.
When $q>D_1$ is prime this still leaves
every nonzero frequency. The reduction holds whatever
the arithmetic structure of the coefficients.

\subsect{Two large sieve estimates}
For a trigonometric polynomial $Z$ of degree at most $Y$
and points separated by $\Delta$ on $\T$, we use
\[
     \sum_j|Z(\theta_j)|^2\ll (Y+\Delta^{-1})
                              \int_{\T}|Z(\theta)|^2\dd\theta .
\]
This form of the additive large sieve \cite{MV} follows
by the proof of \eqref{eq:sample} with $Z$ in place of
$T^2$ and disjoint arcs of length $\Delta$. We also use
its multiplicative consequence
\begin{equation}\label{eq:mls}
    \sum_{f\le R}\frac f{\ph(f)}\sum_{\chi\bmod f}^{*}
           \abs{\sum_{n\sim N} b_n\chi(n)}^2
       \ll (N+R^2)\norm b_2^2 ,
\end{equation}
where the star on characters means primitive.
Recall the short deduction. For $\chi$ primitive, the
additive transform $\sum_{u\bmod f}\chi(u)\e_f(bu)$
equals $\ov{\chi(b)}\tau_\chi$ with $|\tau_\chi|=\sqrt f$.
For $(b,f)>1$ the vanishing follows by multiplying $u$
by a unit congruent to one modulo $f/(b,f)$ on which
$\chi$ is nontrivial. Such a unit exists by primitivity.
Parseval then gives the magnitude. Expand each primitive
character by this identity, apply Bessel's inequality on
the units to the additive sums at reduced fractions of
denominator $f$, and use their spacing across $f\le R$.
This gives \eqref{eq:mls}, including the trivial character
of conductor one.

For $q\sim Q$ and an interval $I$ put
$B_q(\chi,I)=\sum_{n\in I}\beta_n\chi(n)$. Choose disjoint
subintervals $I_j$ of $(N,2N]$ separately at each $q$.
We claim
\begin{equation}\label{eq:induced}
 \frac1Q\sum_{q\sim Q}
       \sum_{\substack{\chi\bmod q\\\mathrm{cond}(\chi)\sim R}}
            \sum_j |B_q(\chi,I_j)|^2
      \ll \cL^B (R^{-1}+R/N)N^2
                 \qquad(1/2\le R\le 2Q).
\end{equation}
Here and below $B$ may increase by an absolute amount.

First use a single fixed interval with coefficients $b_n$
supported on it. Write $q=fs$ where $f\sim R$ is the
conductor. Insert $\sum_{g\mid(n,s)}\mu(g)$ in the sum
against the primitive character modulo $f$. Cauchy's
inequality over $g$ costs $\tau(s)$ in the square. For
each $f,g$ we have
\[
   \frac1Q\sum_{\substack{s\sim Q/f\\g\mid s}}\tau(s)
     \ll \frac{\tau(g)\cL}{fg},
\]
by $\tau(gr)\le\tau(g)\tau(r)$ and the elementary mean
bound on $\tau$. Apply \eqref{eq:mls} to
$b_n\indc{g\mid n}$, use $f\sim R$, and sum
$\tau(g)/g$ for $g\le 2Q$. We get
$\ll\cL^B R^{-1}(N+R^2)\norm b_2^2$.
For varying disjoint $I_j$ use the same binary tree as
in \eqref{eq:disjoint}. Each $I_j$ costs $O(\cL)$ by
Cauchy's inequality and no node is repeated at a given
$q$. Sum over the whole tree, using disjointness of the
supports at each depth. The fixed interval estimate now gives
\eqref{eq:induced}.

\subsect{The two projections}
Consider a rectangle first. Define
\[
   A(k)=\sum_{m\in J}\alpha_{q,m}\e_q(-km),\qquad
   v(x)=\sum_{\substack{n\in I\\(n,q)=1\\c/n\equiv x\bmod q}}\beta_n
          \quad(x\bmod q).
\]
The vector $v$ vanishes off the units. Let $P_{\cF}$ be
orthogonal projection on the span of the characters modulo
$q$ with conductors in $\cF$, extended by zero off the units.
For a vector $w$ use
$\widehat w(k)=\sum_{x\bmod q} w(x)\e_q(kx)$.
Then
\[
   C_q(F)=\frac1q\sum_k A(k)\widehat{P_{>F}v}(k),
   \qquad
   H_q(D_1)=\frac1q\sum_{d_q(k)>D_1} A(k)\widehat v(k).
\]
Indeed $\sum_x v(x)\ov{\chi(x)}=\ov{\chi(c)}B_q(\chi,I)$.
We have to estimate the small conductors at large additive
denominators and the large conductors at small additive
denominators.

Fix $d\mid q$ and let $k/q=b/d$ be reduced. For a character
of conductor $f$ the normalized transform
$\widehat\chi(k)/\ph(q)$ vanishes unless $f\mid d$, by
averaging over the kernel of reduction of the units to $d$.
Otherwise, with $\chi_d$ the induced character modulo $d$,
it is
\[
    \frac{\ov{\chi_d(b)}}{\ph(d)}
                   \sum_{x\bmod d}\chi_d(x)\e_d(x).
\]
The last sum has absolute value at most $\sqrt f$.
Indeed, writing $d=fl$ and imposing $(x,l)=1$ by
M\"obius inversion on $r\mid l$, a term with $r\mid x$
vanishes if $(r,f)>1$. In the other terms, summing over
$x/r$ in a fixed class modulo $f$ gives zero unless
$r=l$. Thus the sum is $\mu(l)\chi^*(l)\tau_{\chi^*}$,
where $\chi^*$ is the primitive character modulo $f$.
This also covers the zero frequency, for which $d=1$.

Distinct characters factoring through $d$ induce distinct
characters there. Orthogonality in $b$ therefore gives
\begin{equation}\label{eq:leak}
  \sum_{d_q(k)>D'}\abs{\widehat{P_{\cF}v}(k)}^2
     \ll \tau(q)\cL\,\frac{F'}{D'}
               \sum_{\mathrm{cond}(\chi)\in\cF}|B_q(\chi,I)|^2
       \qquad(\cF\subset[1,F']).
\end{equation}
In fact the multiplier of each square is bounded by
$\sum_{d\mid q,\,d>D',\, f\mid d} f/\ph(d)$.
Here $d/\ph(d)\ll\cL$ and there are at most $\tau(q)$
summands. For $F'\le X^{1/10}$ the last sum of squares in
\eqref{eq:leak} is $\ll N\norm{\beta\ind_I}_2^2$
by \eqref{eq:mls} applied to
$\beta_n\indc{n\in I,\ (n,q)=1}$ at this fixed $q$.
Also
\[
 \sum_k|A(k)|^2\le(q+M)\norm{\alpha_q\ind_J}_2^2,\qquad
 \sum_{d_q(k)\le X^{1/5}}|A(k)|^2
                    \ll M\norm{\alpha_q\ind_J}_2^2
\]
by Parseval with multiplicities and the additive large
sieve, respectively. For the latter, $X^{2/5}\le M$.

\subsect{Combining the bounds}
For conductors in $[1,F']$, $F'\le X^{1/10}$, restrict to
any subset of the denominators $d>D'$. By Cauchy's
inequality in $k$ and \eqref{eq:leak}, the square of this
part at $q$, divided by $X^2$, is
\[
  \ll \frac{\tau(q)\cL}{q^2}\left(1+\frac QM\right)\frac{F'}{D'} .
\]
Using $\sum_{q\sim Q}\tau(q)\ll Q\cL$, we find that the
contribution to the quadratic mean divided by $X$ is
\[
           \ll\cL\sqrt{(1+Q/M)F'/D'} .
\]
First use $(F',D')=(F,D_1)$ and then
$(X^{1/10},X^{1/5})$. We have $Q/M\le X^{1/76}$
in \eqref{eq:transrange}. Hence both contributions are
$O(X^{-1/100})$.
Thus on the side
$d>D_1$ we are done, and on $X^{1/5}<d\le D_1$ it
suffices to treat conductors greater than $X^{1/10}$.

On $d\le\min(D_1,X^{1/5})$ only $F<f\le D_1$ can
occur in $P_{>F}$. For a dyad $f\sim R$ use Parseval
in the form
\[
 \sum_{k\bmod q}\abs{\widehat{P_{\cF}v}(k)}^2
     =\frac{q}{\ph(q)}
           \sum_{\mathrm{cond}(\chi)\in\cF}|B_q(\chi,I)|^2 .
\]
Apply Cauchy's inequality with the restricted bound for
$A$, then \eqref{eq:induced}. The cost after summing
dyads is $\ll\cL^B(F^{-1/2}+(D_1/N)^{1/2})$, using
$q/\ph(q)\ll\cL$. For $X^{1/5}<d\le D_1$ use the full
bound for $A$ in the same argument. The remaining cost is
\[
        \ll \cL^B\sqrt{(1+Q/M)(X^{-1/10}+D_1/N)} .
\]
Since $(1+Q/M)X^{-1/10}\ll F^{-1}$, this proves
\eqref{eq:transfer} on rectangles.

For a monotone boundary, decompose prefixes in $m$
as in the proof of \eqref{eq:monotone}, now with a tree
ending at individual integers. At each depth the rectangles
$J_j\times I_j$ have both the $J_j$ and the $I_j$ disjoint.
Use Cauchy's inequality in $j,k$ together. The sums of
$\norm{\alpha_q\ind_{J_j}}_2^2$ and $\norm{\beta\ind_{I_j}}_2^2$
over $j$ are at most $M$ and $N$, respectively, so the
pointwise estimates have the same cost as on one rectangle.
The bound
\eqref{eq:induced} already allows the disjoint $I_j$.
Summing the depths proves Proposition~\ref{prop:transfer}.

%% file: weights.tex
\section{Weights with small Fourier norm}\label{sec:weights}

We can now pay for Fourier inversion only in the estimate
that saves a power. This separates the condition on small
characters from the bound on the Fourier norm.

Say that a weight on $m\sim M$ has Fourier norm at most
$A$ if it can there be written
\[
           \alpha_{q,m}=\int_{\T}\e(m\xi)\dd\nu_q(\xi),
                   \qquad \norm{\nu_q}_{\rm TV}\le A
\]
for a finite complex measure of total variation at most $A$.
Fourier inversion on the integers gives the admissible bound
\[
           A=\int_{\T}\abs{\sum_{m\sim M}\alpha_{q,m}\e(-m\xi)}
                                                    \dd\xi .
\]
Indeed the polynomial inside the absolute value is a
density for $\nu_q$. Alternatively, sample this density
on a grid of $L>2M$ equally spaced points and give each
point its sampled value divided by $L$. Orthogonality
recovers every coefficient on the dyad for each translate
of the grid. Averaging the total variation over the
translates gives the displayed integral, so one translate
has cost at most $A$. A single point mass represents a
pure phase at cost one.

We use the following interval Siegel--Walfisz condition
for a sequence $\lambda$ on $r\sim Y$. For every $A,C>0$,
all $f\le\cL^C$ and every nonprincipal character
$\chi\bmod f$, including imprimitive characters, require
\begin{equation}\label{eq:sw}
         \max_{I'\subset(Y,2Y]}
           \abs{\sum_{r\in I'}\lambda_r\chi(r)}
                           \ll_{A,C} Y\cL^{-A}.
\end{equation}
The maximum is over intervals. For a family of sequences
we require the implied constants to be uniform.

\Needspace{14\baselineskip}
\begin{thm}\label{th:weights}
Assume \eqref{eq:cumrange}, $\norm{\alpha_q}_2\le\sqrt M$,
$\norm\beta_2\le\sqrt N$ and a common upper bound $A_0$
for the Fourier norms of the $\alpha_q$. With
$\omega$ as in \eqref{eq:omega}, put $\delta=\omega$
for rectangles and $\delta=40\omega/47$ with a monotone
boundary. For every $\eta>0$ and some absolute $B$,
uniformly for $1\le F\le X^{1/64}$, we have
\begin{equation}\label{eq:cut}
 \sum_{q\le Q_0}|C_q(F)|+\sup_{1\le Q\le Q_0}\cM_Q(C(F))
     \ll_\eta X\left(A_0 X^{-\delta+\eta}+\cL^B F^{-1/2}\right).
\end{equation}
If $A_0\le X^{\delta-\eta}$ for some fixed $\eta>0$ and either $\beta$ or the family
of $\alpha_q$ satisfies \eqref{eq:sw}, then for every $A>0$,
\begin{equation}\label{eq:nolocal}
  \sum_{q\le Q_0}|C_q(1)|+\sup_{1\le Q\le Q_0}\cM_Q(C(1))
                    \ll_{A,\eps,\eta} X\cL^{-A}.
\end{equation}
The constants in this conclusion can depend on the data
of \eqref{eq:sw}. Both assertions are uniform in the
domains $\cR_q$, the classes and the weights with these
bounds.
\end{thm}

For $M=N=\sqrt X$ and $1/2\le\theta<35/69$ the first
term of the minimum in \eqref{eq:omega} applies.
Thus at $Q_0=X^\theta$ we can take
\[
  A_0\le X^{(35-69\theta)/94-\eta}
\]
even with the boundary. On rectangles the denominator
$94$ can be replaced by $80$. At $\theta=1/2$ the two
limiting exponents are $1/188$ and $1/160$.

\begin{proof}
First take $\alpha_{q,m}=\e(m\xi)$ and $D_1=D=X^{1/16}$.
The difference $H_q(D)-(S_q-L_q)$ consists of the
Ramanujan terms on $d>D$ and the small denominators other
than the one removed. The estimates in
Section~\ref{sec:phases} apply also on $\cR_q$, since for
each $n$ the sum on $m$ is still over an interval and the
bounds for the geometric sums are uniform. The normalized
cost is
\[
          \pre D^{-1/2}+D^2/M+(1+Q/M)/D .
\]
Thus \eqref{eq:shorter} at $K=1$ and
\eqref{eq:monotone} give $\cM_Q(H(D))\pre X^{1-\delta}$
in their respective ranges. For each modulus we may take
the supremum over $\xi$ and then integrate, paying $A_0$.
Indeed $H_q(D)$ is linear in $\alpha_q$, and the pure
phase bound holds with the supremum inside the mean.
Apply Proposition~\ref{prop:transfer} to the original
weights without this factor. Since $N\ge X^{15/31}$,
$Q/M\le X^{1/76}$ and $F\le X^{1/64}$, the remaining
power errors are absorbed by the second term of
\eqref{eq:cut}, also after summing dyads.

To restore small conductors, take $F=\cL^K$ for a fixed
$K$ large enough in terms of $A$ and $B$. This is an
admissible cutoff for all sufficiently large $X$.
Each nonprincipal
character of conductor $f\le F$ in the difference between
$C_q(1)$ and $C_q(F)$ is induced by a primitive character
$\chi^*\bmod f$. There are at most $F^2$ such characters.
Use the variable with condition \eqref{eq:sw} as the inner
variable, writing $\lambda$ for its sequence and $Y$ for
its length. The section of the domain is always an interval
since the boundary is monotone. For each such interval
$I'$ we need
\begin{equation}\label{eq:indsmall}
    \sum_{\substack{r\in I'\\(r,q)=1}}\lambda_r\chi^*(r)
     =\sum_{g\mid q}\mu(g)\sum_{\substack{r\in I'\\g\mid r}}
                                    \lambda_r\chi^*(r).
\end{equation}
For squarefree $g\le\cL^P$, use
$\indc{g\mid r}=\sum_{e\mid g}\mu(e)\indc{(e,r)=1}$.
Equivalently, for every $g$ we have
\[
  \mu(g)\indc{g\mid r}=\sum_{e\mid g}\mu(g/e)\indc{(e,r)=1}
\]
by M\"obius inversion of $\indc{(e,r)=1}=\sum_{a\mid(e,r)}\mu(a)$.
Each resulting character $\chi^*(r)\indc{(e,r)=1}$ is
nonprincipal modulo $fe\le\cL^{K+P}$, by surjectivity of
reduction on units. For fixed $K,P$ the number of terms
is polynomial in $\cL$, so \eqref{eq:sw} gives arbitrary
logarithmic saving on this part. The other variable costs
$O(X/Y)$ by Cauchy's inequality.

For $g>\cL^P$ the inner sum of \eqref{eq:indsmall} is
$O(Y/\sqrt g)$ by Cauchy's inequality, since there are
at most $2Y/g$ multiples of $g$ up to $2Y$. We have
\[
 \frac1Q\sum_{q\sim Q}\left(\sum_{\substack{g\mid q\\g>\cL^P}}
                g^{-1/2}\right)^2
    \ll \cL\sum_{g>\cL^P}\frac{\tau(g)}{g^2}
    \ll \cL^{1-P/2}.
\]
This follows by Cauchy's inequality over the divisors
and summing $\tau(q)$ over multiples of $g$. Use \eqref{eq:cut} with $\eta/2$
for the term involving $A_0$. Take $P$ large enough to absorb $F^2$, the factor $q/\ph(q)\ll\cL$,
the number of dyads and the desired saving. This gives
\eqref{eq:nolocal}.
\end{proof}

\begin{cor}\label{cor:sw}
Fix $\eps,\rho>0$. Consider a family of
$(M,N,Q_0,\beta)$ satisfying \eqref{eq:cumrange},
$\norm\beta_2\le\sqrt N$ and $Q_0\ge X^\rho$.
Then \eqref{eq:sw} on $\beta$ is equivalent to
\eqref{eq:nolocal} for every $A>0$, uniformly for all
pure phases $\alpha_{q,m}=\e(m\xi_q)$, domains and
reduced classes. All constants are uniform on the family.
\end{cor}

\begin{proof}
For sufficiency, $\delta$ in Theorem~\ref{th:weights}
has a positive lower bound depending only on $\eps$.
A real dyad may contain more than $M$ integers. Apply the
theorem to $\e(m\xi_q)/2$, whose squared norm is at most
$(M+1)/4\le M$, and multiply the bound by two.

Conversely, \eqref{eq:nolocal} bounds each individual sum
up to $Q_0$. Fix $C>0$. For large $X$ every $q=f\le\cL^C$
satisfies $q\le Q_0$ and $2q\le M$. Set
$K=\lfloor M/q\rfloor\ge M/(2q)$, take $c=1$ and take $J=(M,\lfloor M\rfloor+Kq]$.
This gives exactly $K$ complete periods inside $(M,2M]$. At $\xi=b/q$ the sum $S_q$ divided
by $K$ is
\[
  \sum_{\substack{n\in I\\(n,q)=1}}\beta_n
  \left(\e_q(b/n)-
    \frac1{\ph(q)}\sum_{x\bmod q}^*\e_q(bx)\right).
\]
For any nonprincipal $\chi\bmod q$, extend $\chi(1/x)$
by zero off the units and expand it as $\sum_b a_b\e_q(bx)$.
By Parseval $\sum_b|a_b|^2=\ph(q)/q$, so
$\sum_b|a_b|\le\sqrt q$. Multiply the display by $a_b$
and sum over $b$. The average vanishes since inversion
permutes the units and $\chi$ is nonprincipal. Hence
\[
  \abs{\sum_{n\in I}\beta_n\chi(n)}
       \le \frac{\sqrt q}{K}\max_b|S_q|
       \le \frac{2q^{3/2}}{M}\max_b|S_q|.
\]
To obtain order $A$ in \eqref{eq:sw} use order $A+3C/2$
for these rational phases. Bounded $X$ is covered by
Cauchy's inequality after increasing the constant.
\end{proof}

Theorem~\ref{th:weights} can be compared with the
conductor cutoff in \cite[Theorem~1.4]{Pouly2026SlopesVtwo}.
That first moment estimate for a fixed class has a cost
of order $1/F$ up to logarithms for divisor-bounded
coefficients. The square root loss here comes from the
quadratic norm, with only an $\ell^2$ bound on the
coefficients. In fact the exponent $-1/2$ of $F$ is forced
in that norm even for bounded coefficients.

To see this, take equal integral lengths, an odd prime
$f\le X^{\delta/2}$ with $f\le Q_0$ and $F=f/2$.
Use a nonprincipal character $\chi\bmod f$ for both
$\alpha_{q,m}=\chi(m)$ and $\beta_n=\chi(n)$.
By finite Fourier inversion and Cauchy's inequality
we can take $A_0=\sqrt f$. At $q=f$, use $c=1$ and
intervals consisting of $\gg M/f$ and $\gg N/f$ full
periods. Only the principal character is subtracted and
its contribution vanishes. The congruence term equals
$f-1$ on every pair of periods, so $|C_f(F)|\gg X/f$.
This gives a lower bound $\gg XF^{-1/2}$ for
$\cM_{f/2}(C(F))$, whereas $A_0X^{-\delta}\ll
F^{-1/2}X^{-\delta/2}$.

For example, let $f$ run through primes at least five and
put $M=N=Q_0=f^{320}$. On rectangles $\delta=1/160$.
With $\eta=1/320$ we have $A_0 X^{-\delta+\eta}\le f^{-3/2}$.
Thus replacing $F^{-1/2}$ by $F^{-1/2-\kappa}$ for any
fixed $\kappa>0$ fails even with an arbitrary fixed power
of the logarithm.

%% file: primes.tex
\section{Free factors in the prime identity}\label{sec:primes}

The untwisted estimate applies directly to the terms in
which one free variable is sufficiently long.
Let $x$ be large, $k\ge2$ fixed and $z=(2x)^{1/k}$.
With $\mu_z(n)=\mu(n)\indc{n\le z}$, Heath-Brown's
identity \cite[Lemma~1, (6)]{HBid} gives on $x<l\le2x$
\begin{equation}\label{eq:HB}
 \Lambda(l)=
  \sum_{j=1}^k(-1)^{j-1}\binom kj
     (\mu_z^{*j}*\mathbf1^{*(j-1)}*\log)(l).
\end{equation}
Here $*$ is Dirichlet convolution, $\mathbf1(n)=1$ and
the zeroth power is its convolution unit $\delta_1$.
Indeed $\Lambda*\mathbf1=\log$, and the omitted term
$\Lambda*(\delta_1-\mu_z*\mathbf1)^{*k}$ vanishes because
each of the $k$ factors after $\Lambda$ is supported on
integers greater than $z$.

\begin{cor}\label{cor:HB}
Split the factors of \eqref{eq:HB} into $(2^{i-1},2^i]$,
$i\ge0$, including $(1/2,1]$. Keep their positions
distinct. Call the factors $\mathbf1$ and $\log$ free. Let $a(l)$
be the sum of the terms from any subcollection of boxes
each having at least one free factor of dyadic scale
$M\ge x^\alpha$, where $37/76<\alpha<1$ is fixed.
Count each selected box once, with its coefficient in
\eqref{eq:HB}, even if several factors qualify.
Then for $0<\theta<(16+38\alpha)/69$ there exists
$\delta>0$ such that
\[
  \sum_{q\le x^\theta}
       \max_{c,\,x\le y\le2x}
       \abs{\sum_{x<l\le y} a(l)\Delta_q(l;c)}
         \ll_{k,\alpha,\theta} x^{1-\delta}.
\]
\end{cor}

\begin{proof}
Choose one such factor per box and call its variable $m$.
Combine the others into the coefficient of $n$, splitting
this product into dyads if needed. Set aside the signed
binomial coefficient, which is $O_k(1)$. The remaining
coefficient is bounded by $\tau_{2k}(n)\log(2x)$, where $\tau_j$ counts ordered
factorizations into $j$ positive integers. Its $\ell^2$
norm is at most $x^{o(1)}\sqrt N$ on a dyad $n\sim N$,
by the divisor bound. For a contributing dyad $X=MN\asymp x$.
For $\theta<(16+38\alpha)/69$ we have
$\log M/\log X\ge\alpha-O(1/\log x)$, so a fixed
positive margin remains in \eqref{eq:cumrange}, using
the untwisted extension if $M>X^{16/31}$. For bounded
$N$, including $n=1$, direct counting gives error at most
one per $n$ before the weights. Apply the estimate with
product cutoff twice, at $y$ and at $x$, using partial
summation in $m$ for a logarithm. The power saving absorbs the
$O_k((\log(2x))^{2k+1})$ choices of dyads.
\end{proof}

For $k=2$ the term with $j=2$ has two truncated M\"obius
factors and two free factors. All four can have size
$x^{1/4}$ up to constant factors. Neither free variable
then meets the hypothesis. Even the product of the two
free variables has a multiplicity depending on its
divisors. Controlling such weights at the same level
remains a separate question.

%% file: references.tex
\Needspace{6\baselineskip}
\subsect{Acknowledgement}
I thank Runbo Li for suggesting the study of balanced
bilinear sums in a fixed residue class beyond the square-root
level for general moduli. His question led to
\cite{Pouly2026SlopesVtwo} and to this work.

\Needspace{7\baselineskip}
\subsect{Formalisation}
The \href{https://github.com/Vulkin-prog/kloosterman-numerators-lean/tree/10eb0438cc093ea16e70c6c03ead90046f72bcfa}{Lean development at \texttt{10eb0438cc09}}
uses Lean and Mathlib 4.37.1. The
\href{https://github.com/Vulkin-prog/kloosterman-numerators-lean/blob/10eb0438cc093ea16e70c6c03ead90046f72bcfa/NumeratorsChallenge.lean}{29 formal statements}
cover all eleven numbered results, with supporting
identities, examples and quantitative variants.
They are archived in
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-24-000224&version=1}{\texttt{PALOMAR-2026-12-24-000224}, version~1}.
The \href{https://github.com/Vulkin-prog/kloosterman-numerators-lean/blob/10eb0438cc093ea16e70c6c03ead90046f72bcfa/docs/proof-map.md}{proof map} links
the statements to their proofs. The proofs use only
\texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound} as axioms. No analytic estimate is
assumed. The twelve finite checks in Lean~4.35.0 from
the \href{https://doi.org/10.5281/zenodo.25572690}{first edition}
are separate from these statements.

The formal proof of Proposition~\ref{prop:block}
uses primes in $(U,64U]$ with an elementary count,
replacing $4QU/N$ by $128QU/N$ in the bound for the
difference. It uses finite Fourier inversion to remove
intervals. For the Weil--Estermann bound we adapt
Dorsey's proof \cite{Dorsey} at prime modulus, following
Harcos \cite{Harcos}, and supply the prime power and
common divisor arguments. The
\href{https://github.com/Vulkin-prog/paper-p1-lean/tree/67f875699ea5bb249823294259d81bddda0f16c8}{P1 formalisation}
supplies divisor estimates, and the
\href{https://github.com/Vulkin-prog/prime-variance-lean/tree/ee507c1dca1c2d8ad825ade691d9069d1abea1ce}{prime variance library}
supplies character and sampling estimates. Further
\href{https://github.com/Vulkin-prog/kloosterman-numerators-lean/blob/10eb0438cc093ea16e70c6c03ead90046f72bcfa/docs/changes.md}{proof notes} describe the alternatives
in the counting, interval and conductor arguments.

\Needspace{6\baselineskip}
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, bibliography, computations
and internal reviews. It developed and checked the Lean
proofs, adapted earlier code and revised the manuscript.
The formal checks apply to the Lean statements. The
script \texttt{numerators\_checks.py} tests finite examples
by exact arithmetic. No independent human verification
or full human understanding of the arguments is claimed.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10pt}{12.4pt}\selectfont
\interlinepenalty=10000

\endgroup